\documentclass[11pt]{article}
\usepackage[letterpaper,left=0.98in,right=0.98in,top=0.90in,bottom=0.93in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,tikz,needspace,float}
\usepackage{hyperref}
\definecolor{ink}{RGB}{32,46,59}
\definecolor{lake}{RGB}{15,93,108}
\definecolor{rust}{RGB}{150,70,37}
\definecolor{rulegray}{RGB}{167,174,177}
\hypersetup{colorlinks=true,linkcolor=lake,citecolor=lake,urlcolor=lake,
  pdftitle={The metric dimension of Hamming graphs with growing alphabets},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfkeywords={metric dimension, Cartesian product, Hamming graph, resolving set, static black-peg Mastermind}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\F}{\mathbb F}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\cy}{\mathrm{cy}}

\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    \let\footnote\thanks
    {\LARGE\@title\par}\vskip0.85em
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}\vskip0.55em
    {\normalsize\@date\par}
  \end{center}\vskip0.6em}
\makeatother
\title{\bfseries The metric dimension of Hamming graphs\\with growing alphabets}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.
ORCID \href{https://orcid.org/0009-0009-2486-2485}{0009-0009-2486-2485}.}
\qquad Peiwei Wu\thanks{ORCID \href{https://orcid.org/0009-0008-3096-1669}{0009-0008-3096-1669}.}}
\date{December 9, 2026}
\begin{document}
\maketitle

\begin{abstract}
For a Cartesian product of four complete graphs, we determine the metric dimension up to a bounded additive error, uniformly in the four orders. The leading term is an explicit nonconvex piecewise linear function \(\Phi_4\), and the error lies in \([-11,16)\). On the diagonal, where all four alphabets have size \(a\), the leading term is \(32a/19\). The matching construction repeats a block of 32 landmarks on 19 colors per coordinate. If the two largest orders are \(v\le A\), the metric dimension is exactly \(A-1\) whenever \(A\ge2v+1\). At \(A=2v\) it can be larger. For each fixed number \(d\ge2\) of equal factors, the ratio of metric dimension to alphabet size tends to a limit \(c_d<2\). We prove that \(\log(1/(2-c_d))=\Theta(d\log d)\) as \(d\) grows, and that \(126/71\le c_5\le228/125\).
\end{abstract}


\section{Introduction}\label{sec:intro}

A landmark in a product of cliques records the number of coordinates in which an unknown vertex differs from it. Equivalently, it gives the number of agreements. In static black-peg Mastermind, the landmarks are guesses chosen before any answers are seen, and each answer is this agreement count. How many guesses suffice to distinguish every pair of secrets when the number of coordinates is fixed and the alphabets grow?

For a graph \(G\), a set \(Q\subseteq V(G)\) is \emph{resolving} if the vector \((d_G(x,r))_{r\in Q}\) distinguishes the vertices \(x\). Its minimum size is the metric dimension. We write
\[
 D_d(a_1,\ldots,a_d)=\dim(K_{a_1}\mathbin{\square}\cdots\mathbin{\square}K_{a_d}),
 \qquad H(d,a)=K_a^{\square d}.
\]
All finite orders are positive. A factor of order one can be suppressed, and the one-vertex graph has dimension zero.

C\'aceres et al.~\cite[Theorem~6.1]{caceres} determined the metric dimension of a product of two cliques. For three equal cliques, J\"ager and Drewes~\cite{jd} obtained \(D_3(a,a,a)=\lfloor3a/2\rfloor\) for \(a\ge2\). Gledel and J\"ager~\cite{gj,gjf} settled the unequal case \(a\le b\le c\) when \(3a\le b+c\), including the exceptional value \(D_3(4,6,6)=8\) on the boundary. In the strict range \(3a>b+c\), their general lower and upper bounds differ by one~\cite[Table~1, Theorems~13 and~14]{gj}. Jung~\cite[Theorem~2]{jungodd} proved the required lower bound for odd sums \(a+b+c\ge5\) and verified four further even-sum values. The even-sum lower bound of Wu and Peng~\cite[Theorem~1.1]{wp}, together with these results, gives \(D_3=\lfloor(a+b+c)/2\rfloor\) throughout the strict range apart from the one-vertex graph.

A fourth coordinate raises a compatibility question. For orders \((3,3,4,5)\), each three-coordinate projection admits five landmarks, yet no single choice of five landmarks resolves all four projections simultaneously~\cite[Theorem~4]{jungtable}. Jung's table records both equality with the largest proper-subproduct dimension and strict inequality~\cite[Appendices~A and~C]{jungtable}. We ask how large the difference can be as the alphabets grow and how it depends on their relative sizes.

There are two natural orders of limits even for equal alphabets. With alphabet size \(a\ge2\) fixed, Jiang and Polyanskii~\cite{jp} proved that \(\dim H(d,a)=(2+o(1))d/\log_a d\) as \(d\to\infty\). Here we first fix \(d\). For \(x\in[0,\infty)^d\) take positive orders \(a_i(t)=\max(1,\lfloor tx_i\rfloor)\), and write \(\Phi_d(x)\) for the limit of \(D_d(a_1(t),\ldots,a_d(t))/t\) when it exists. A zero coordinate represents a vanishing growth rate. On the diagonal put \(c_d=\Phi_d(1,\ldots,1)\). Our high-dimensional result describes the sequence of these limits as \(d\to\infty\).

\Needspace{15\baselineskip}
\begin{theorem}[Four factors]\label{th:four}
For \(0\le s\le u\le v\le A\), put
\[
 \begin{split}
 P&=\max\{A,\;2(v+A)/3,\;(u+v+A)/2\},\\
 L&=(4A+6(s+u+v))/13,\qquad
 m=\max\{0,\min(3s-A-u,\,3u-A-v)\}.
 \end{split}
\]
The limit exists, and
\begin{equation}\label{eq:phi}
 \Phi_4(s,u,v,A)=\max\{P,\;L-2m/247\}.
\end{equation}
For every integer \(1\le s\le u\le v\le A\),
\begin{equation}\label{eq:error}
 -11\ \le\ D_4(s,u,v,A)-\Phi_4(s,u,v,A)\ <\ 16.
\end{equation}
In particular \(c_4=32/19\), and \(D_4(19k,19k,19k,19k)\le32k\) for every positive integer \(k\).
\end{theorem}

\begin{theorem}[The diagonal in arbitrary dimension]\label{th:gap}
For every fixed \(d\ge2\) the limit \(c_d\) exists and \(c_d<2\). As \(d\to\infty\),
\[
 \log\frac{1}{2-c_d}=\Theta(d\log d).
\]
\end{theorem}

\begin{theorem}[Five factors]\label{th:five}
The five-factor diagonal satisfies
\[
                         \frac{126}{71}\le c_5\le\frac{228}{125}.
\]
\end{theorem}

Why should a nonconvex function arise? A single configuration of landmarks can be copied arbitrarily often if its color classes satisfy the criterion in Section~\ref{sec:copy}. Two configurations with this property can still collide when used together. The four-factor proof traces this incompatibility to paths of length two in the graph formed by the two-row color classes. Which paths can occur is recorded by a tournament on the four coordinates. Two classes of tournaments give different linear bounds, attained by different families of configurations. On the diagonal, Appendix~\ref{app:counts} gives a direct count for \(32/19\).

In five coordinates the analogous pairs of labels have three possible owners. We obtain the lower bound by counting the allowed patterns and the upper bound by combining blocks with two or three matching labels. In large dimension we count longer paths. Their different label orders produce the factorials governing \(2-c_d\).

The function \(P\) in Theorem~\ref{th:four} is the leading term of the largest proper subproduct. Section~\ref{sec:consequences} determines where \(\Phi_4=P\). On finite orders it also gives a sharp sufficient condition for \(D_4=A-1\), namely \(A\ge2v+1\). The following slices exhibit the change in slope when only the smaller orders vary.

\begin{corollary}[Unequal slices and nonconvexity]\label{cor:slices}
For \(0\le s,b\le A\),
\[
\begin{aligned}
 \Phi_4(s,A,A,A)&=
 \begin{cases}
 3A/2 & 0\le s\le 7A/12,\\
 (16A+6s)/13 & 7A/12\le s\le2A/3,\\
 (308A+108s)/247 & 2A/3\le s\le A,
 \end{cases}\\[2pt]
 \Phi_4(s,s,A,A)&=
 \begin{cases}
 4A/3 & 0\le s\le11A/18,\\
 (10A+12s)/13 & 11A/18\le s\le2A/3,\\
 (194A+222s)/247 & 2A/3\le s\le A,
 \end{cases}\\
 \Phi_4(b,b,b,A)&=\max\{A,(6A+26b)/19\}.
\end{aligned}
\]
For \(A>0\) the first slice has left derivative \(6/13\) and right derivative \(108/247\) at \(s=2A/3\). Hence \(\Phi_4\) is nonconvex.
\end{corollary}

For example, let \(f(s)=\Phi_4(s,12,12,12)\). Then
\(f(8)-\tfrac12(f(7)+f(9))=3/247\). If one could freely combine the optimal blocks for the two outer points, their union would give the opposite midpoint inequality. Figure~\ref{fig:slice} magnifies this small bend.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=7.15cm,y=20cm]
  \draw[->,ink] (0,-.012)--(1.035,-.012);
  \draw[->,ink] (0,-.012)--(0,.212);
  \foreach \y/\lab in {0/{3/2},.1/{8/5},.18421053/{32/19}} {
    \draw[rulegray] (-.008,\y)--(0,\y);
    \node[left] at (-.01,\y){\(\lab\)};
  }
  \draw[rulegray,densely dotted] (0,.18421053)--(1,.18421053);
  \foreach \x/\v in {0/{0},.5833333/{\tfrac{7}{12}},.6666667/{\tfrac{2}{3}},1/{1}}{
    \draw[ink] (\x,-.012)--(\x,-.016);
    \node[below,font=\footnotesize] at (\x,-.017){\(\v\)};
  }
  \draw[rulegray,densely dotted] (.6666667,-.01)--(.6666667,.03846154);
  \draw[ink,line width=1.35pt] (0,0)--(.5833333,0);
  \draw[rust,line width=1.6pt] (.5833333,0)--(.6666667,.03846154);
  \draw[lake,line width=1.35pt] (.6666667,.03846154)--(1,.18421053);
  \foreach \x/\y in {.5833333/0,.6666667/.03846154,1/.18421053}
     \fill[ink] (\x,\y) circle[radius=1.5pt];
  \node[anchor=west] at (0,.23){\(\Phi_4(s,A,A,A)/A\)};
  \node[anchor=east] at (1.035,-.048){\(x=s/A\)};
\end{scope}
\begin{scope}[shift={(9.05cm,1.5cm)},x=3.85cm,y=.29cm]
  \node[anchor=west,align=left,font=\footnotesize] at (-.03,10.55){Difference from the middle line\\in units of \(10^{-3}\)};
  \draw[->,ink] (0,-8.8)--(0,3.8);
  \draw[->,ink] (0,0)--(1.05,0);
  \draw[rulegray,densely dotted] (0,-8)--(1,-8);
  \node[left,font=\footnotesize] at (0,0){\(0\)};
  \node[left,font=\footnotesize] at (0,-8){\(-8\)};
  \draw[rust,line width=1.45pt] (0,0)--(.2,0);
  \draw[lake,line width=1.3pt] (.2,0)--(1,-8.09717);
  \fill[ink] (.2,0) circle[radius=1.4pt];
  \node[above,font=\footnotesize] at (.2,0){\(2/3\)};
  \node[above,font=\footnotesize] at (1,0){\(1\)};
  \node[below right,font=\footnotesize] at (.97,-8.55){\(x\)};
\end{scope}
\end{tikzpicture}
\caption{The horizontal segment has height \(3/2\). The next segments follow \((16+6x)/13\) and \((308+108x)/247\). At right, subtracting the middle line makes the small downward change in slope visible. The right panel starts at \(x=7/12\).}\label{fig:slice}
\end{figure}

\section{Color classes and copying}\label{sec:copy}

We use \emph{peg} for a coordinate, \emph{color} for one of its values, and \emph{row} for a landmark. A board is a list of rows. Repetitions may be removed once a construction is complete. For color \(c\) on peg \(i\) let \(C_i(c)\) be the set of rows on which that color occurs. Write \(\ind_C\) for its incidence vector. The vector of agreements with a secret \(x\) is \(\sum_i\ind_{C_i(x_i)}\). Subtracting its entries from \(d\) gives the distance vector.

A \emph{partial relation} is an equality of two sums of these incidence vectors with at most one color from each peg on either side. Cancel identical peg-color choices and require at least one choice to remain. The \emph{signature} \((M,N)\) records the sets of pegs still used on the two sides. Omitting a peg and selecting an unused color both contribute zero to the sum, but only the latter puts the peg in the mask. Call the relation \emph{balanced} if \(M=N\). A board resolves exactly when it has no balanced relation. Indeed a collision gives one by cancellation, and equal masks can be completed to two secrets by the same choices on the remaining pegs. In particular, a resolving board misses at most one color on each peg. This is a color-class formulation of the one-hot kernel criterion for equal alphabets~\cite[Theorem~2.2]{ltbl} and the exchange criterion for three pegs~\cite[Lemma~2.2]{wp}.

In a disjoint union of boards, each block uses its own colors on every peg. A resolving board is \emph{repeatable} if every positive number of copies resolves. Two copies can fail when the first admits a partial relation and the second supplies exactly the choices needed to balance it.

\begin{lemma}[Copying and augmentation]\label{lem:copy}
A resolving board is repeatable precisely when it has no partial relation with \(M\cap N=\varnothing\). If all orders are at least two, a resolving board can be made repeatable by adding at most \(\gamma_d\) rows, where
\[
 \gamma_3=4,\qquad \gamma_4=11,\qquad
 \gamma_d=1+(3^d-2^{d+1}+1)/2\quad(d\ne3,4).
\]
\end{lemma}
\begin{proof}
Place a relation with disjoint masks on one copy and its reverse on a second. The combined relation is balanced. Conversely, suppose two secrets collide on several copies. Sum their responses over copies at each original row position. This gives the responses of the two secrets with their copy indices erased. Resolution of the original board forces the underlying colors to agree on every peg. After identical choices are canceled, a surviving color must have moved from one copy to another. Restriction to any copy involved in a move gives a nonempty relation with disjoint masks.

First add a row that uses the missing color on each peg that has one and any present color on each remaining peg. Every color now occurs, so every relation with disjoint masks has two nonempty sides. For fixed disjoint \(M,N\) there is at most one assignment of colors giving a relation. Indeed, subtracting two different assignments would give a nonempty balanced relation. Up to interchanging sides, there are \((3^d-2^{d+1}+1)/2\) such mask pairs. Each relation can be broken by one row that matches just one of its specified colors. Adding rows preserves every inequality already achieved. This gives the general count.

For three and four pegs we can break several relations in one row. Write \(S=M\cup N\) for the support of an unordered mask pair. Consider a list of pairs in which each support introduces a peg outside the union of its predecessors. Fill one row successively along the list. At a pair admitting a relation, fill all its unassigned pegs except one fresh peg arbitrarily. Using the specified color or any other color there changes the signed total by one, so one choice breaks the relation. Subsequent assignments leave this total unchanged. A pair admitting no relation imposes no condition.

On four pegs there are \(6,12,7\) unordered mask pairs of support sizes \(2,3,4\), respectively. Assign each two-element support to a triple containing it. A triple contains only three pairs, so it receives at most three requests. Assign a different one of its three bipartitions to each request. Extend the resulting six lists by six distinct full-support bipartitions. Of the six triple bipartitions left, order those with the same support consecutively and pair the \(j\)th with the \((j+3)\)rd for \(1\le j\le3\). Each pair has distinct supports, since no support occurs more than three times. The seventh full-support bipartition is a list by itself. Including the initial row gives \(1+6+3+1=11\) rows. On three pegs, pair each of the three two-element supports with a different bipartition of the full support. This gives \(1+3=4\) rows.
\end{proof}

For a family of blocks with fresh colors, start with \((\varnothing,\varnothing)\) and adjoin signatures one at a time, taking the union on each side. An addition is allowed when its positive mask is disjoint from the accumulated positive mask, and likewise for the negative masks. Every union of blocks from the family resolves exactly when this closure contains no nonempty balanced pair. Indeed, a collision restricts to a relation on each active block. Conversely, realize each summand of a balanced pair on a fresh block and use identical colors on the remaining pegs.

Here is how two individually repeatable blocks can fail this test. Write \(e_j\) for a row unit vector and \(E_{jk}=e_j+e_k\). In the tetrahedron of Section~\ref{sec:blocks}, peg \(0\) supplies singletons, peg \(1\) contains the pair \(01\), and peg \(2\) the pair \(02\). In a second block, give peg \(3\) the singletons and put pairs \(12\) and \(01\) on pegs \(2\) and \(1\), respectively, as in \(H(3;1,2)\) below. The two blocks have relations
\[
 \underbrace{e_2+E_{01}=e_1+E_{02}}_{(\{0,1\},\{0,2\})},
 \qquad
 \underbrace{e_0+E_{12}=e_2+E_{01}}_{(\{3,2\},\{3,1\})}.
\]
Row indices are local to each block. On combining the relations, each side uses each of the four pegs exactly once. Repeating the first relation alone would use peg \(0\) twice on each side. Lemma~\ref{lem:libraries} describes families in which arbitrary mixtures are possible.

\begin{lemma}[Changing alphabets]\label{lem:change}
Shrinking any collection of alphabets costs at most \(d\) added rows. Enlarging them costs at most one plus the total increase. Projection onto any subset of pegs resolves the corresponding subproduct~\cite[Corollary~3.2]{caceres}.
\end{lemma}
\begin{proof}
If the board is empty, resolution forces all orders to be one. Otherwise choose one of its rows as a reference. On each peg retain its color as \(0\), relabeling colors if necessary, and recode every discarded query color to \(0\). The reference is now the all-zero row. For each shrunk peg \(i\) whose retained order is at least two, append one copy of that row with \(0\) changed to \(1\) on peg \(i\). Subtracting the reference response gives \(\ind_{\{x_i=1\}}-\ind_{\{x_i=0\}}\), which determines whether that coordinate of the secret is zero. This information recovers the original response at every recoded entry. On an order-one peg the entry of the secret is already known.

For enlargement use the zero reference and one variant for each new color. A positive difference identifies a new color. Two colliding secrets would therefore have the same new coordinates. Replacing these by the same old colors leaves the difference of their old row responses unchanged, contradicting resolution. Finally, hold the omitted secret coordinates fixed in a projection. Their contributions to the difference cancel.
\end{proof}

\begin{lemma}[Ray limits]\label{lem:limit}
For fixed \(d\), \(\Phi_d\) exists on the nonnegative orthant, is continuous and positively homogeneous. On a positive integral ray \(u\),
\[
 \Phi_d(u)=\inf_{m:\,\min_i mu_i\ge2}\frac{R(mu)}m ,
\]
where \(R\) denotes the minimum size of a repeatable board. In particular \(c_d\le c_{d+1}\).
\end{lemma}
\begin{proof}
For all eligible \(m\), \(D_d(mu)\le R(mu)\le D_d(mu)+\gamma_d\). Use \(\lceil n/m\rceil\) copies and shrink to \(nu\). The resulting upper limit of \(D_d(nu)/n\) is at most \(R(mu)/m\), while for eligible \(n\) we have \(\inf_m R(mu)/m\le R(nu)/n\le (D_d(nu)+\gamma_d)/n\), giving the matching lower limit. Integer rounding also gives the rational-ray limits by rescaling. Lemma~\ref{lem:change}, applied through the coordinatewise maximum, gives
\[
 |D_d(a)-D_d(b)|\le\|a-b\|_1+d+1.
\]
Thus the limiting values on positive rational points are 1-Lipschitz in the \(\ell^1\) norm. Approximation by those points bounds both limits at every real point by their common continuous extension. The same argument applies to positive orders \(a_i(t)=tx_i+o(t)\), including sublinear orders where \(x_i=0\). Homogeneity follows by rescaling, and monotonicity in \(d\) by projection.
\end{proof}

\Needspace{7\baselineskip}
\section{The doubleton graph}\label{sec:local}

A repeatable board uses every color, and no two pegs have the same class, by Lemma~\ref{lem:copy}. Let \(V_i\) be the rows singleton on peg \(i\) and \(T\) the rows singleton on no peg. These sets partition the \(q\) rows. Write \(v_i=|V_i|\), \(t=|T|\), \(\delta_i=2a_i-q\), \(e_i=\sum_{C\text{ on }i}(|C|-2)_+\), and \(E=\sum_i e_i\). Counting entries on each peg relative to two per color gives
\begin{equation}\label{eq:count}
 v_i=\delta_i+e_i,\qquad q=\sum_i v_i+t=\sum_i\delta_i+E+t .
\end{equation}
For every subset \(B\) of pegs, \(\sum_{i\in B}\delta_i\le q\), hence
\(q\ge2\sum_{i\in B}a_i/(|B|+1)\). In four factors the three largest proper bounds give \(q\ge P\).

Represent each doubleton by the edge joining its rows, labeled by its peg. The graph is simple, and each label is a matching. Call rows in \(V_i\) \emph{type \(i\)} and let \(N_i(z)\) be the labels of edges from \(z\) to \(V_i\).

\begin{lemma}[Local restrictions]\label{lem:local}
An edge cannot join different types. A pair of labels can belong to \(N_i(z)\) for at most one type \(i\) over all rows \(z\). At a row \(z\in T\) draw \(p\to i\) for \(p\in N_i(z)\). These arrows have distinct tails, and their underlying two-element sets pairwise intersect.
\end{lemma}
\begin{proof}
An edge between distinct types splits into the sum of its endpoint singletons on two other pegs. For the second assertion, let \(e_p,e_r\) be edges to distinct rows \(x,y\in V_i\) from a common row. Then \(\ind_{e_p}-\ind_{e_r}=\ind_{\{x\}}-\ind_{\{y\}}\). Subtract the corresponding identity at a second type \(j\), keeping the same order \(p,r\). This gives a balanced relation, and the distinct singletons on peg \(i\) survive cancellation. Finally, two arrows \(p\to i\), \(r\to j\) at \(z\) give the identity \(\ind_{e_p}+\ind_{\{y\}}=\ind_{e_r}+\ind_{\{x\}}\), where \(x,y\) are the respective typed endpoints. Four distinct indices would give disjoint masks. Each tail occurs at most once because a label is a matching.
\end{proof}

For four factors, the two indices outside a pair of labels \(\{p,r\}\) are the possible types \(i\) with \(\{p,r\}\subseteq N_i(z)\). Assign the pair to its unique witnessing type if it has one, and otherwise to either eligible type. Call this type its \emph{owner}. Between the two eligible types direct a tournament edge from the owner to the other type. Thus if type \(2\) owns the label pair \(01\), the tournament edge is \(2\to3\). The local arrows at a row in \(T\) have the edge label as tail and the endpoint type as head.

At any row, the labels in \(N_i(z)\) form a clique of pairs owned by \(i\). A type owning all three eligible pairs is a \emph{source}. Formula~\eqref{eq:count} alone suggests \(q=8a/5\) on the diagonal by setting \(t=E=0\). At equality every type would be present and every type-\(i\) row would have three matching neighbors of its own type. All four types would then have to be sources in the same tournament.

On a typed row, call a nonsingleton position \emph{internal} if it belongs to a doubleton whose other row has the same type. At a \emph{noninternal} position the class has size at least three or its edge goes to \(T\). If the tournament has no source, each typed row must have at least one noninternal position. A pairwise intersecting collection of two-element sets lies in a star or a triangle. Indeed two intersecting edges determine their common vertex, and an edge avoiding it must join their other ends. A triangle has only three possible tails. Four distinct tails in a star would send three edges into its center type, making that type a source. Thus \(T\) pays for at most \(3t\) noninternal positions, and large classes pay for at most \(3E\), since \(k\le3(k-2)\) for \(k\ge3\). Now \(3(t+E)\ge\sum_i v_i\ge\sum_i\delta_i\). By~\eqref{eq:count},
\begin{equation}\label{eq:nosource}
 19q\ge8\sum_i a_i \qquad\text{if the tournament has no source}.
\end{equation}

Of the 64 labeled tournaments, 24 are transitive and 8 have a source above a directed triangle. We call the latter case \emph{cyclic}. Of the 32 without a source, 24 have sorted outdegrees \((1,1,2,2)\) and 8 have \((0,2,2,2)\).

\Needspace{8\baselineskip}
\section{Two source tournaments}\label{sec:facets}

Put the source on peg \(0\) and call \(1,2,3\) the peripheral pegs. In the order \(01,02,03,12,13,23\) of label pairs we may take their owners to be \((2,1,1,0,0,0)\) for the transitive tournament and \((3,1,2,0,0,0)\) for the cyclic tournament. We will prove
\begin{equation}\label{eq:facets}
 \begin{aligned}
 13q&\ge4a_0+6a_1+6a_2+6a_3 &&\text{(transitive)},\\
 247q&\ge78a_0+114a_1+116a_2+108a_3 &&\text{(cyclic)}.
 \end{aligned}
\end{equation}
The second inequality also holds with the three peripheral coefficients cyclically rotated.

\subsection{Six edges through two centers}

Call a row of \(T\) a \emph{center} and an edge from it to a typed row a \emph{spoke}. Three spokes can meet at a center under the local restrictions of Lemma~\ref{lem:local}. Pairing such centers on the source peg suggests a diagonal construction with 20 rows on 12 colors per peg. It consists of one tetrahedron together with four centers and twelve peripheral rows, as described in Section~\ref{sec:blocks}. The three spokes at either center are allowed in isolation. Following their internal neighbors across the pair reveals the collision.

For a spoke \(p\to i\) with \(p,i>0\), let \(c=6-p-i\) be the third peripheral peg. At the typed endpoint \(v\), assign the spoke grade zero if \(c\) is noninternal, grade one if \(c\) is internal but its partner \(v_c\) is noninternal on peg \(0\), and grade two if both positions are internal. All other spokes have grade zero.

Suppose \(z,z'\in T\) are joined by a \(0\)-edge. Take a grade-two spoke \(p\to i\) at \(z\) and a positive-grade spoke \(r\to j\) at \(z'\), allowing \(i=j\). Set \(c'=6-r-j\). From type \(i\) to type \(j\) the walk in Figure~\ref{fig:path} has six successive labels \(0,c,p,0,r,c'\). Write \(r_0,\ldots,r_6\) for its row positions and \(E_k=e_{r_{k-1}}+e_{r_k}\) for the indicator of edge \(k\). The end singletons complete the equality
\[
            e_{r_0}+E_2+E_4+E_6=E_1+E_3+E_5+e_{r_6}.
\]
Each side counts every row position once, with multiplicity if the walk revisits a row. Consequently the combination
\begin{equation}\label{eq:cross}
             |\{i,c,0,c'\}|=|\{0,p,r,j\}|=4
\end{equation}
is forbidden. Each side would use every peg once, and the two classes on peg \(0\) are distinct because one edge lies inside \(V_i\) and the other joins \(z,z'\). They survive even if \(i=j\) and the end singletons cancel. Figure~\ref{fig:path} gives an example of each choice of endpoint types. In the cyclic construction of Section~\ref{sec:blocks}, the centers belong to triples on peg \(0\). This removes the middle edge of the exchange.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.72cm,y=1cm,font=\small]
 \fill[lake!6,rounded corners=3pt] (-.33,-.37) rectangle (2.33,.41);
 \fill[black!5,rounded corners=3pt] (2.67,-.37) rectangle (4.33,.41);
 \fill[rust!6,rounded corners=3pt] (4.67,-.37) rectangle (6.33,.41);
 \foreach \x/\lab in {0/0,2/p,4/r}{
  \draw[rust,densely dashed,line width=1.3pt] (\x,0)--(\x+1,0);
  \node[above,rust] at (\x+.5,.03){\(\lab\)};
 }
 \foreach \x/\lab in {1/c,3/0,5/{c'}}{
  \draw[lake,line width=1.3pt] (\x,0)--(\x+1,0);
  \node[above,lake] at (\x+.5,.03){\(\lab\)};
 }
 \foreach \x in {0,...,6} \fill[ink] (\x,0) circle[radius=2.2pt];
 \node[below] at (3,-.04){\(z\)};
 \node[below] at (4,-.04){\(z'\)};
 \node at (1,-.68){type \(i\)};
 \node at (3.5,-.68){centers in \(T\)};
 \node at (5.5,-.68){type \(j\)};
 \node[above,lake] at (0,.52){singleton \(+i\)};
 \node[above,rust] at (6,.52){singleton \(-j\)};
\end{tikzpicture}
\caption{A six-edge exchange through paired centers. Solid edges have positive sign and dashed edges negative sign. For \(i=1,p=3,j=2,r=1\) the two signed peg lists are \((1,2,0,3)\) and \((0,3,1,2)\). For \(i=j=1,p=2,r=3\) they are \((1,3,0,2)\) and \((0,2,3,1)\).}\label{fig:path}
\end{figure}

\subsection{An integer discharging certificate}

To prove~\eqref{eq:facets}, give each row a score whose total bounds the desired linear form. A typed row may have positive score. We seek payments \(S\) that move its excess along spokes to the centers, allowing two centers joined on peg \(0\) to pay together. The grade of a spoke carries the information about the neighboring row needed for the six-edge test. A signed transfer \(F\) on an internal edge can balance its two endpoints without changing the total. Table~\ref{tab:prices} gives one feasible choice of payments and transfers for each tournament.

Write \((W,B)=((4,6,6,6),13)\) in the transitive case and \(((78,114,116,108),247)\) in the cyclic case, and let \(\rho=1,2\), respectively. A row \(v\) has capacity \(\kappa_p(v)=6,3,2\) at a singleton, a doubleton, or a larger class on peg \(p\). Each color receives at least six units on its rows, so \(\sum_v\kappa_p(v)\ge6a_p\). Setting \(d(v)=\rho(\sum_pW_p\kappa_p(v)-6B)\), it therefore suffices to prove the aggregate inequality \(\sum_v d(v)\le0\). Individual rows can have positive score; the spoke payments \(S_{pi}(g)\) and internal-edge transfers \(F_{pi}\) in Table~\ref{tab:prices} redistribute positive scores from typed rows to centers.

\begin{table}[htbp]\centering
\caption{Transfers for the two source tournaments. A triple is the spoke payment \(S_{pi}(g)\) for \(g=0,1,2\). A single entry applies at grade zero. All payments into type \(0\) vanish. Only the displayed internal corrections are used.}\label{tab:prices}
\smallskip
\begin{tabular}{c@{\qquad}rr@{\qquad}rr}
\toprule
 &\multicolumn{2}{c}{Transitive}&\multicolumn{2}{c}{Cyclic}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
\(p\to i\)&\(S_{pi}\)&\(F_{pi}\)&\(S_{pi}\)&\(F_{pi}\)\\
\midrule
\(0\to1\)&1& &99&\\
\(0\to2\)&4& &57&\\
\(0\to3\)&4& &153&\\
\(1\to2\)&\(2,2,0\)&4&\(114,171,228\)&\(-171\)\\
\(1\to3\)&\(2,2,0\)&\(-2\)&\(99,27,0\)&153\\
\(2\to1\)&\(4,5,6\)&1&\(99,117,0\)&99\\
\(2\to3\)&\(4,2,0\)&\(-2\)&\(81,27,180\)&\(-27\)\\
\(3\to1\)&\(2,5,6\)&1&\(117,117,216\)&\(-117\)\\
\(3\to2\)&\(4,2,6\)&\(-2\)&\(114,171,0\)&57\\
\bottomrule
\end{tabular}
\end{table}

For \(v\in V_i\) let \(I(v)\) be its internal labels and put \(b(v)=\ind_{\{0\in I(v)\}}\). Write \(v_p\) for its partner on an internal edge of label \(p\). The typed-row test is
\begin{equation}\label{eq:typed}
 d(v)\ \le\ \sum_{\text{spokes at }v} S_{pi}(g)
       +\sum_{\substack{p\in I(v)\\p,i>0}}F_{pi}\bigl(b(v)-b(v_p)\bigr).
\end{equation}
At a center \(z\) set \(d'(z)=d(z)+\sum_{\text{spokes at }z}S_{pi}(g)\). Require \(d'(z)\le0\) when its \(0\)-class is large or its \(0\)-partner is typed. When \(z,z'\in T\) are joined on peg \(0\), require \(d'(z)+d'(z')\le0\). Summing these inequalities with~\eqref{eq:typed} cancels each spoke payment. The two terms involving \(F_{pi}\) on an internal edge also cancel, since they have opposite signs at its two ends. This gives \(\sum_v d(v)\le0\).

For example, a type-\(1\) row in the cyclic block \(V\) of Section~\ref{sec:blocks} has capacity vector \((3,6,3,3)\). Its score is \(2(78\cdot3+114\cdot6+116\cdot3+108\cdot3-6\cdot247)=216\), exactly the payment \(S_{31}(2)\) on its grade-two spoke. The center at the other end has score \(-624\). Its three payments are \(228,180,216\), summing to \(624\).

Here are the complete ranges and operations for checking the inequalities in Table~\ref{tab:prices}. Every row of an arbitrary board occurs in one of the following profiles.

\begin{enumerate}
\item At type \(i\), choose independently internal, spoke, or large for each of the other three labels. Keep \(I\) when every pair in \(I\) is owned by \(i\). For each internal \(p>0\) with \(i>0\), try both bits \(b(v_p)\). For a spoke with \(p,i>0\) the grade is \(1+b(v_c)\) if \(c\in I\), and zero otherwise. Substitution in~\eqref{eq:typed} tests the typed profile.
\item At a center, each of the four labels may go to a type different from that label, go to a center, or be large. Reject disjoint arrows and any pair entering a common type that does not own it. Give every peripheral-to-peripheral spoke every grade independently. Calculate \(d'\), retaining its maximum for each list of positive-grade triples \((p,i,g)\) when the \(0\)-partner is a center. All other profiles are tested singly.
\item Form unordered pairs of the retained lists, allowing equal lists. The obstruction~\eqref{eq:cross} uses only positive-grade triples, so every profile with the same list has the same forbidden partners. Discard a pair exactly when a grade-two spoke on either list and a positive-grade spoke on the other satisfy~\eqref{eq:cross}. For each remaining pair it suffices to add the two retained maxima and test the sign.
\end{enumerate}

For each tournament there are 123 typed profiles and 1,053 center profiles, including 702 centers tested singly. The 65 retained lists give 2,145 unordered pairs. Of these, 1,525 are forbidden and the other 620 satisfy the score inequality. In each of the three tests the minimum slack is zero. Allowing the grades to vary independently at a center enlarges the set tested, so these inequalities apply to every board. The \href{https://github.com/zxcipo753/metric-dimension-hamming-growing-alphabets/blob/v1.1.0/verify/four_factor_facets.py}{integer certificate and its verification code} contain the charges and all three tests.

\subsection{Forgetting the labels}

For the rest of the four-factor calculation, the sorted coordinate order in vectors of coefficients is \((A,v,u,s)\). Write
\[
 E_1=(78A+114v+116u+108s)/247,\quad
 E_2=(78A+116v+108u+114s)/247,\quad G=\max(E_1,E_2).
\]
In the transitive case the smallest right side of~\eqref{eq:facets} puts the source on \(A\), giving \(L\). In the cyclic case exchanging the largest order with the source decreases every rotated bound, since \(78\) is the smallest coefficient. One cyclic orientation of the three peripheral orders has a rotation assigning \(116,114,108\) in decreasing order to \(v,u,s\). This is at least both \(247E_1-78A\) and \(247E_2-78A\). In the other orientation the three rotations assign \((114,116,108),(116,108,114),(108,114,116)\). The third is bounded by the first because \(6v+2u\ge8s\). Thus the least cyclic bound is \(G\).

The source-free bound~\eqref{eq:nosource} is at least \(G\). Indeed \(8/19=104/247\), and the excess \(26A\) at the largest order covers the peripheral coefficient increases, whose sum is 26. Every repeatable board consequently satisfies
\begin{equation}\label{eq:lower}
                      q\ \ge\ \max\{P,\min(L,G)\}.
\end{equation}
The maximum of \(L\) and \(G\) would require the same board to meet the bounds of both source tournaments.

\section{Blocks attaining the four-factor bound}\label{sec:blocks}

The two source tournaments lead to two families of blocks. Within a family their color counts and row counts add. Across families a relation in one block may complete a relation in another, as in the example following Lemma~\ref{lem:copy}. We first describe the partitions, then determine which combinations resolve.

\subsection{Three elementary partitions}

The \emph{tetrahedron} \(U\) has rows \(j=0,1,2,3\). Peg \(0\) is singleton. Pegs \(1,2,3\) give respectively the matchings \(01|23,\ 02|13,\ 03|12\) of \(K_4\). Vertical bars separate classes.

In \(H(i;p,r)\) the rows are \(\mathbb Z/6\). Peg \(i\) is singleton, \(p\) gives \(01|23|45\), \(r\) gives \(12|34|50\), and the fourth peg gives \(024|135\). Let \(H_i\) use the two other labels of \(\{0,1,2\}\) in increasing order as \(p,r\), for \(i=0,1,2\). Set
\[
 K=H(1;0,3),\qquad C_i=H(i;0,1+(i\bmod3))\quad(1\le i\le3).
\]

The block \(V\) has rows \((h,j)\) with \(0\le h\le3\), \(j\in\mathbb Z/6\). On peg \(0\) give layer zero the classes \(012|345\) and give each other layer the matching \(01|23|45\). On peripheral peg \(p\) give layer \(p\) six singletons, pair \((0,j)\) with \((1+(p\bmod3),j)\) for each \(j\), and put \(12|34|50\) on the remaining layer. Distinct classes on each peg have fresh colors. The construction with paired centers discussed above uses the same four layers of length four, the even and shifted matchings of a four-cycle on the peripheral layers, and \(01|23\) on the source peg of layer zero. Every center then has three grade-two spokes. A pair of centers realizes~\eqref{eq:cross} with \(i=1,p=3,j=2,r=1\).

\begin{table}[htbp]\centering
\caption{The two compatible families. The vector lists the numbers of colors on pegs \(0,1,2,3\), followed by the row count.}\label{tab:blocks}
\smallskip
\begin{tabular}{cl@{\qquad}cl}
\toprule
Transitive&Profile&Cyclic&Profile\\
\midrule
\(U\)&\((4,2,2,2\,;\,4)\)&\(U\)&\((4,2,2,2\,;\,4)\)\\
\(H_1\)&\((3,6,3,2\,;\,6)\)&\(V\)&\((11,15,15,15\,;\,24)\)\\
\(H_2\)&\((3,3,6,2\,;\,6)\)&\(C_1\)&\((3,6,3,2\,;\,6)\)\\
\(K\)&\((3,6,2,3\,;\,6)\)&\(C_2\)&\((3,2,6,3\,;\,6)\)\\
&&\(C_3\)&\((3,3,2,6\,;\,6)\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:libraries}
Every nonempty disjoint union within either family of Table~\ref{tab:blocks} is repeatable. The transitive family may also include \(H_0\).
\end{lemma}
\begin{proof}
Encode a class \(C\) as \(w(C)=\sum_{j\in C}5^j\), numbering rows from zero. Sums of at most four classes have the row multiplicities as their base-five digits. For each peg either select a color or omit the peg. Group the resulting tuples by their integer sum, with omitted pegs contributing nothing. In each pair of distinct tuples in a group, cancel matching choices peg by peg and record the remaining mask pair in both orientations. This enumerates all reduced partial relations.

The tetrahedron gives just the six signatures \((\{0,p\},\{0,r\})\), with \(p,r\) distinct peripheral pegs. Each \(H(i;p,r)\) gives the two signatures obtained by transferring between \(p\) and \(r\) with \(i\) on both sides. The block \(V\) gives 32 signatures. Applying the closure in Section~\ref{sec:copy} gives 13 states for \(U,H_0,H_1,H_2,K\) and 39 for \(U,V,C_1,C_2,C_3\), including the empty state in both counts. Neither has a nonempty balanced state. These bounds can be checked by the two loops \file{partial_masks} and \file{closure} in \file{boards.py}. With these labels \(H_0\) or \(H_1\) can also be added to \(U,V\) individually, whereas \(U,V,H_2\) gives a collision.
\end{proof}

For nonnegative integers \(h,k\) with \(h+k>0\), the board \(hU+kV\) has orders \((4h+11k,2h+15k,2h+15k,2h+15k)\) and \(4h+24k\) rows. The diagonal choice \(2U+V\) resolves all \(19^4=130321\) secrets in 32 rows. Its typed row counts are \((8,6,6,6)\), its excess vector is \((2,0,0,0)\), and its six centers lie in the two source triples. Copying and shrinking give \(D_4(a,a,a,a)\le32\lceil a/19\rceil+4\).

Two simpler repeatable diagonal boards are the four blocks \(H(i;i+1,i+2)\) with labels modulo four, of total profile \((14,14,14,14\,;\,24)\), and \(U+C_1+C_2+C_3\), of profile \((13,13,13,13\,;\,22)\). At most two transfers fit on four pegs, and the first board uses a different transfer pair at each type. Two transfers of the same type would reuse its singleton peg on both signs. The second board belongs to the cyclic family.

\subsection{Cones of attainable profiles}

For block color vectors \(b_j\) and row counts \(\ell_j\), the real cost to cover \(x=(A,v,u,s)\) is the least \(\sum_j\ell_j n_j\) with \(n_j\ge0\) and \(\sum_j b_jn_j\ge x\) coordinatewise. Surplus colors may subsequently be removed. The corresponding dual polytope consists of \(y\ge0\) with \(b_j\cdot y\le\ell_j\). Its maximum \(y\cdot x\) equals the real cost by linear programming duality. We also give direct block decompositions below, so attainment can be checked without invoking duality.

Intersect every four independent boundary planes of the dual polytope, retaining intersections that satisfy all inequalities. At a vertex the tight normals span the space, since otherwise a short displacement perpendicular to them is feasible in either direction. Thus the enumeration includes every vertex. Each polytope is bounded because \(U\) has four positive orders. For decreasing coordinates \(A\ge v\ge u\ge s\), we may discard \(y\) if another vertex dominates all its prefix sums, by summation by parts. For the transitive family the remaining forms are \(A,2(A+v)/3,(A+v+u)/2,L,L'\), and for the cyclic family they are \(A,2(A+v)/3,E_1,E_2,X,Y\), where
\[
 L'=(2v+6u+18s)/13,\quad X=(6A+6v+8u)/13,\quad Y=(6A+8v+6s)/13 .
\]
Thus the two costs are
\begin{equation}\label{eq:costs}
 F_{\tr}=\max(P,L,L'),\qquad F_{\cy}=\max\{A,2(A+v)/3,G,X,Y\}.
\end{equation}
The larger polytope has just nine defining inequalities, giving at most \(\binom94=126\) four-wise intersections. The generator data are precisely Table~\ref{tab:blocks}. The routine \file{library_vertices} solves the systems by rational elimination.

Here is how the two cones meet. Put \(x_1=A+u-3s,\ x_2=A+v-3u\). Direct subtraction gives
\[
 X-L=2x_1/13,\quad Y-L=2x_2/13,\quad
 E_j-L=2x_j/247\quad(j=1,2),\quad L'-L=4(3s-A-v)/13.
\]
If \(\max(x_1,x_2)\ge0\), then \(3s\le A+v\), so \(L'\le L\) and \(G\ge L\). Thus the transitive family attains the right-hand side of~\eqref{eq:lower}. Suppose now that \(g=-x_1\) and \(h=-x_2\) are nonnegative. We have \(3u\ge A+v\) and \(u\le v\), hence \(2v\ge A\) and \(P=(A+v+u)/2\). Directly,
\[
 26(L-P)=4g+h,\qquad G=L-\frac{2\min(g,h)}{247}\ \ge\ P .
\]
The same differences give \(X,Y\le G\). The cyclic family therefore has cost \(G\), again attaining~\eqref{eq:lower}. In both regions the chosen family has real cost
\[
 F(s,u,v,A)=\max\{P,\min(L,G)\}=\max\{P,L-2m/247\}.
\]
We use \(F\) for this expression until we identify it with the ray limit. In the cyclic region the active form within \(G\) switches between \(E_1\) and \(E_2\) along \(x_1=x_2\).

Appendix~\ref{app:rays} gives explicit optimal block decompositions on the fourteen rays of the subdivided ordered orthant. These provide a second proof that the indicated profiles are attainable.

\subsection{Uniform error for finite orders}

Take positive integral orders and an optimal real combination in the family selected above. We round the six-row blocks first and the tetrahedron \(U\) last. Let \(f\in[0,1)\) be the fractional part of a six-row coefficient. Replacing \(f\) by a whole block costs at most \(6(1-f)\) extra rows. Replacing it by \(3fU\) also covers its color counts, at extra cost \(6f\). Thus a single six-row type costs at most three extra rows to round. We can do better for two types together, since their largest color counts occur on different pegs.

In the transitive family, let \(f\ge g\) be the fractional parts of \(H_1,H_2\), in either order. At each peripheral peg the two fractions together require at most \(6f+3g\) colors, and at the source they require \(3(f+g)\). They can both be covered by \((3f+3g/2)U\), at extra cost \(6f\). Use this replacement for \(f\le3/4\). Otherwise round the larger fraction up and treat the smaller separately. Either choice costs at most \(9/2\) extra rows. The remaining six-row type \(K\) costs at most three. Round the combined coefficient of \(U\) up, at extra cost strictly less than four, and shrink using Lemma~\ref{lem:change}, at cost at most four. The total excess is less than \(9/2+3+4+4=31/2\).

In the cyclic family, \(C_1+C_2+C_3\) has color vector \((9,11,11,11)\). The same vector is produced by \((7U+13V)/19\), at cost \(340/19<18\). If all three \(C_i\) had positive coefficients, replacing their common minimum in this way would lower the cost. Thus at most two occur in an optimum. Write \(f\ge g\) for their fractional parts, using zero for a missing type. The combination \((2f+g)V/5\) covers both fractions. It supplies \(6f+3g\) colors at each peripheral peg and at least \(3(f+g)\) at the source. Its extra cost is \((18f-6g)/5\). If this exceeds three, then \(f>5/6\) and \(g<1/2\). In that case round the larger fraction up and replace the smaller by \(2gV/5\), at extra cost \(6(1-f)+18g/5<3\).

It remains to round the combined coefficient of \(V\). For its fractional part \(t\), the choice between rounding up and using \(15tU/2\) costs at most \(\min\{24(1-t),6t\}\le24/5\). After rounding \(U\) and shrinking, the excess in the cyclic family is strictly less than \(3+24/5+4+4=79/5<16\). All substitutions used blocks in the selected family, so Lemma~\ref{lem:libraries} applies to the integer combination before shrinking. This proves \(D_4<F+16\).

For the opposite inequality, suppose first that \(s\ge2\). Lemma~\ref{lem:copy} makes a minimum board repeatable with at most eleven additional rows, so~\eqref{eq:lower} gives \(D_4\ge F-11\). For \(s=1\), project onto \(u,v,A\). Raise any unit orders to two at a cost of at most four rows and apply the three-peg augmentation at a further cost of at most four. The subset bounds after~\eqref{eq:count} now give \(D_4\ge P-8\), since the enlarged orders dominate \(u,v,A\). With \(s=0\) one has \(L\le(A+v+u)/2\). Raising \(s\) to one increases \(L\) by \(6/13\), so \(F(1,u,v,A)\le P+6/13\). This proves \(D_4\ge F-11\) also in this case.

Finally apply the two finite inequalities to the orders \(a_i(t)\) in Section~\ref{sec:intro} and divide by \(t\). Continuity and homogeneity of \(F\) give \(\Phi_4=F\), including at zero growth rates. This proves Theorem~\ref{th:four}.

\section{Proper subproducts and a dominant factor}\label{sec:consequences}

\subsection{The largest proper subproduct}

Let \((a_1,a_2,a_3,a_4)=(s,u,v,A)\) with \(s\le u\le v\le A\). At finite orders the largest dimension among proper subproducts is given by
\begin{equation}\label{eq:properfinite}
       \max_{\varnothing\ne J\subsetneq\{1,2,3,4\}}
          \dim\!\left(\mathop{\square}_{i\in J}K_{a_i}\right)=D_3(u,v,A).
\end{equation}
By projection it suffices to compare the four triples. We record why \(D_3\) is nondecreasing in each order, since increasing an alphabet in a four-factor product can decrease its dimension (Proposition~\ref{pr:finite}).

For \(a\le b\le c\), put \(B=b+c\) and \(T(b,c)=\max\{c-1,\lfloor 2(B-1)/3\rfloor\}\). For \(3a\le B\) the formula is \(T(b,c)\), with the exception \(D_3(4,6,6)=8\)~\cite[Table~1]{gj}. For \(3a>B\) it is \(\lfloor(a+B)/2\rfloor\), with the singleton graph assigned zero~\cite[Main Theorem]{wp}. Each expression is nondecreasing in every order on its own region. Increasing \(b\) or \(c\) from \(B=3a-1\) to \(B=3a\) leaves the ordinary value \(2a-1\) unchanged. If an increase of the smallest order enters the strict region at \(a'\), then \(B<3a'\) and \(c\le B-a'<2a'\), so both terms defining \(T(b,c)\) are at most \(\lfloor(a'+B)/2\rfloor\). The one-coordinate successors of \((4,6,6)\) all have value eight, and the singleton value is minimal. Sorting after an increment covers ties. This proves~\eqref{eq:properfinite}.

Setting \(s=0\) in~\eqref{eq:phi} gives \(P\). Since a factor of order one may be suppressed, \(P\) is also the leading term of the largest proper subproduct. We now determine where it is the full four-factor leading term.

\begin{corollary}[The proper-subproduct equality locus]\label{cor:locus}
For any active form for \(P\), the corresponding condition below is necessary and sufficient for \(\Phi_4=P\).
\[
\begin{array}{ll}
P=A                              &\text{throughout this region},\\
P=2(A+v)/3                       &s+u\le(2P+A)/3,\\
P=(A+v+u)/2                      &6s\le P+2A .
\end{array}
\]
The tests coincide at ties.
\end{corollary}
\begin{proof}
If \(P=A\), then \(A\ge2v\), whence \(m=0\) and \(L\le A\). If \(P=2(A+v)/3\), then \(3u\le A+v\), so again \(m=0\). Rearranging \(L\le P\) gives the second test. Finally let \(P=(A+v+u)/2\), \(g=3s-A-u\) and \(h=3u-A-v\). Here \(26(L-P)=4g+h\). If \(m>0\), then \(4g+h\ge5m>52m/247\), so the correction in~\eqref{eq:phi} still leaves \(\Phi_4>P\). If \(m=0\), the condition is \(L\le P\), equivalent to \(6s\le P+2A\). When \(m>0\) this last condition already fails. Each criterion is equivalent to the same equality wherever its form is active.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:slices}]
On \((s,A,A,A)\), \(P=3A/2\) and \(m=(3s-2A)_+\). The line \(L\) first reaches \(P\) at \(7A/12\). On \((s,s,A,A)\), \(m=(3s-2A)_+\), while \(P=\max(4A/3,A+s/2)\). The first meeting with \(4A/3\) is at \(11A/18\). For \(s\ge2A/3\) the corrected line is at least \(A+s/2\) (strictly so for \(A>0\)), as is seen at both ends of that interval. These substitutions give the first two displays and the slope drop in Figure~\ref{fig:slice}. In particular \(6/13=114/247>108/247\), which contradicts monotonicity of the slopes of a convex function on a line. On \((b,b,b,A)\), \(m=(2b-A)_+\); the proper form \(A\) wins at \(A\ge2b\) and the corrected line wins at \(A\le2b\). Continuity covers all common endpoints.
\end{proof}

On the plane \((s,u,A,A)\), the two parameters in~\eqref{eq:phi} simplify to \(L=(10A+6s+6u)/13\) and \(m=\max(0,\min(3s-A-u,3u-2A))\). The gap above \(P\) can be small on either of the unequal slices. For example, \(\Phi_4(59,100,100,100)=1954/13\) exceeds \(150\) by \(4/13\), and \(\Phi_4(49,49,80,80)=1388/13\) exceeds \(320/3\) by \(4/39\).

On the slice \((b,b,b,A)\) with \(2\le b\le A<2b\), write \(r=2b-A\). Here \(P=(A+2b)/2\), the largest proper subproduct has dimension \(\lfloor P\rfloor\) by~\eqref{eq:properfinite}, and \(\Phi_4-P=7r/38\). In particular,
\[
             2b-A\ge59\quad\Longrightarrow\quad
             D_4(b,b,b,A)>\lfloor(A+2b)/2\rfloor .
\]
For \(r\ge60\) the leading excess exceeds eleven, so~\eqref{eq:error} gives \(D_4>P\). At \(r=59\) the order \(A\) is odd, hence \(P\) is a half-integer and \(D_4\ge P+413/38-11=P-5/38>\lfloor P\rfloor\).

A simpler global lower estimate is
\[
 D_4(s,u,v,A)\ge(10s+8u+8v+6A)/19-11.
\]
Indeed the linear form is at most \(\Phi_4\) on every ray of Table~\ref{tab:rays}, and hence on each of their linearity regions.

\subsection{A sharp threshold for a dominant factor}

C\'aceres et al.~\cite[Theorem~5.3]{caceres} proved that \(\dim(G\square K_A)=A-1\) for \(A\ge2\dim(G)+1\). For \(G=K_s\square K_u\square K_v\), we give a second sufficient condition depending only on \(v\), the largest of the three smaller orders. Either condition may be used.

\begin{proposition}[Dominant factor]\label{pr:dominant}
Let \(1\le s\le u\le v\le A\). If \(A\ge2v+1\), then
\[
                         D_4(s,u,v,A)=A-1.
\]
The additive constant \(1\) is best possible in a uniform condition \(A\ge2v+C\) with \(C\) integral.
\end{proposition}
\begin{proof}
At least \(A-1\) colors must occur on the last peg. Suppose we assign distinct last colors to \(A-1\) rows. Changing the last secret color contributes a difference in
\[
 \mathcal E=\{0\}\ \cup\ \{\pm e_r\}\ \cup\ \{e_r-e_t:r\ne t\},
\]
where \(e_r\) is the unit vector of row \(r\). It suffices to construct a three-peg prefix on \(2v\) rows such that the response difference of any two distinct triples lies outside \(\mathcal E\). Padding the prefix to \(A-1\) rows preserves this property, since restriction takes a difference of the listed forms to one of the same forms. Secrets with the same first three colors are distinguished by the last colors alone.

For \(v=1\) the product is \(K_A\). For \(v\ge2\) put \(w=2\lfloor v/2\rfloor\). On each of \(w/2\) blocks of four rows, use the three matchings \(01|23,\ 02|13,\ 03|12\), one on each peg. A peg of order \(a_i\) has \(w\) pairs across the blocks. Assign its colors to those pairs by cycling through \(\min(a_i,w)\) colors, taking the two pairs in each block consecutively. Call these colors old. If the peg is nonconstant, the two pairs in each block receive different colors. Every peg has at most one color absent from all blocks, called its new color.

Within a block, associate to each matching the indicator of its first pair minus that of its second. These three contrasts are mutually orthogonal and perpendicular to the all-ones vector. Taking the inner product of a response difference with the \(i\)th contrast isolates the contribution of peg \(i\). If that peg changes color, the absolute inner product is \(0,2,4\) according as neither, one or both of its two selected colors occur in the block. Since at most one color on that peg is new, a change is detected on some block. Thus distinct triples have a nonzero response difference. The sum of its entries on each block is even, since all color classes there have even size. This rules out a unit difference and forces both entries of any \(e_r-e_t\) to lie in the same block.

On that block, precisely two of the three matchings separate \(r\) from \(t\), so the three absolute inner products with \(e_r-e_t\) are \(2,2,0\) in some order. On all other blocks all three products vanish. It follows that exactly two pegs change, each comparing an old color on this block with a color absent from every block. The two old colors occur on opposite sides of the comparison, since the sum of the entries is zero. When \(v\) is even all colors are old, and the \(2w=2v\) rows already suffice.

For odd \(v\), a peg has a new color exactly when its order is \(v\). Thus an old-block difference \(e_r-e_t\) can only come from two pegs of that order. Append two rows. On pegs \(1,2,3\), give the new color, when present, the respective indicators \((1,1),(1,0),(0,1)\). Fill all other entries with old colors. Whenever peg \(i\) has a new color, its indicator minus that of any old color lies in \(S_i\), where
\[
 S_1=\{(1,1)\},\qquad S_2=\{(1,0),(1,-1)\},\qquad S_3=\{(0,1),(-1,1)\}.
\]
The sets \(S_i\) are pairwise disjoint, so the two changes, taken with opposite orientations, cannot cancel on the appended rows. Together with the two nonzero entries on the old blocks, this gives at least three nonzero entries in the full difference, placing it outside \(\mathcal E\). The \(2w+2=2v\) rows therefore have the required property.

\smallskip
\noindent\emph{Sharpness.}
Jung~\cite[Appendix~A]{jungtable} tabulated \(D_4(3,3,3,6)=6\). This is the case \(A=2v\), so it suffices to show why five rows fail. The six prefix rows just constructed, with six distinct last colors, give the upper bound of six.

Suppose five rows resolve. The last peg uses five distinct colors and misses one, so it can cancel every difference in \(\mathcal E\). In the first three pegs, identify each class with its indicator and abbreviate \(e_x\) to \(x\) and \(e_x+e_y\) to \(xy\). Each peg must have class sizes \((2,2,1)\) or \((3,2,0)\). Every other partition has two empty classes, an empty class and a singleton, or two singletons, giving a forbidden difference on that peg alone.

Two pegs cannot share a pair. Subtract the singleton or empty class on each peg from that pair and compare the two differences. Their difference belongs to \(\mathcal E\). Two pegs cannot share a singleton either. Their pairs on the remaining four rows include two intersecting pairs, one from each peg. Subtracting the common singleton from each and taking the difference gives the same obstruction.

At most one peg can have an empty class. If two do, compare their pairs, each against its empty class. Intersecting pairs give a forbidden difference. For disjoint pairs, the triple on the first peg minus the pair on the second is a unit vector, again using empty classes on the opposite sides. If a peg does have an empty class, its pair \(B\) must avoid every singleton \(x\) on the other pegs. Indeed, if \(x\in B\), the peg with singleton \(x\) has a pair \(P'\) disjoint from \(B\). The difference \((B^c-B)-(P'-x)\) then has just one \(+1\) and one \(-1\).

If a peg has an empty class, put that peg third and call its pair \(ab\). Otherwise call the two rows carrying no singleton \(a,b\) and put the peg containing \(ab\) third if it exists. Let \(x,y\) be the singletons on the first two pegs and \(z\) the remaining row. The first two pegs contain neither \(ab\) nor a common pair. Up to exchanging \(a,b\), their partitions must therefore be
\[
                     x|ya|zb,\qquad y|xb|za .
\]
These two pegs give \((ya-x)+(xb-y)=ab\). If the third peg contains \(ab\), let \(T\) be its empty class or its singleton. Subtracting \(ab-T\) leaves zero or a unit vector. Otherwise the third peg is forced to be \(z|xa|yb\), and \(ya+xb+z=zb+y+xa\) gives equal responses. Five rows therefore fail in every case. Any shorter board could be extended to five rows, which proves sharpness.
\end{proof}

\section{Five factors}\label{sec:five}

\subsection{Charging the missing pairs}

With five pegs the ten label pairs each have three eligible owners. A single count of the missing pairs loses information about \emph{which peg} has to supply a large class. We allow separate prices for noninternal positions at each type and for the excess on each peg.

Fix an ownership assignment as in Lemma~\ref{lem:local}. A set of labels different from \(i\) is an \emph{owned clique at \(i\)} if \(i\) owns every pair in it. The empty set and singletons qualify. Call an arrow set allowed if it has distinct tails, no loops, pairwise intersecting underlying pairs, and incoming labels forming an owned clique at every head. Choose nonnegative integers \(h_i,w_{ip}\) for \(p\ne i\), and \(b>0\), such that
\begin{equation}\label{eq:pricesfive}
\begin{aligned}
 h_i&\le\sum_{p\notin H,\,p\ne i}w_{ip}
        &&\text{for every owned clique \(H\) at \(i\)},\\
 \sum_{p\to i} w_{ip}&\le b &&\text{for every allowed arrow set},\\
 3w_{ip}&\le b+h_p &&(p\ne i).
\end{aligned}
\end{equation}
At \(v\in V_i\), the internal labels form such a clique. Thus its noninternal positions carry weight at least \(h_i\). A doubleton to \(T\) is paid for there, with total charge at most \(bt\). A class on peg \(p\) of size \(k\ge3\) pays at most \(k\max_{i\ne p}w_{ip}\le(k-2)(b+h_p)\). Subtracting \(\sum h_pe_p\) from the resulting inequality and using~\eqref{eq:count} gives
\begin{equation}\label{eq:fivebound}
 b(t+E)\ge\sum_i h_i\delta_i,\qquad
 q\ge\sum_i(1+h_i/b)(2a_i-q).
\end{equation}

\begin{lemma}\label{lem:fiveprice}
Every assignment on five pegs has prices satisfying~\eqref{eq:pricesfive} and \(8\sum_i h_i\ge23b\).
\end{lemma}
\begin{proof}
List the ten unordered pairs lexicographically and encode an assignment by its ten owners. Iterate all \(3^{10}=59049\) strings in increasing order. When a string is visited for the first time, mark every image under the 120 permutations of the pegs, relabeling both the pair and its owner. This gives 513 representatives. For 482 of them take \(b=9\). Let \(k_i\) be the maximum size of an owned clique at \(i\), let \(w_{ip}\) be \(0,2,3\) according as \(k_i=4,\,k_i=3,\,k_i\le2\), respectively, and put \(h_i=(4-k_i)w_{ip}\). For the other 31 use Table~\ref{tab:fiveprices} in the appendix.

For each representative and each type \(i\), test the first inequality on every subset of the four other labels whose pairs have owner \(i\). For the second, give each of the five tails independently either no head or one of the four other heads. Discard disjoint arrows and any two distinct tails entering a common head that does not own their pair. Sum \(w_{ip}\) over the retained arrows and compare with \(b\). Test \(3w_{ip}\le b+h_p\) on all 20 positions and finally compare \(8\sum_i h_i\) with \(23b\). These finite comparisons hold for every representative. The integer implementation in \file{five_factor_lower.py} also checks that the union of the relabelings has size 59049 and every tabulated row occurs.
\end{proof}

On the diagonal write \(\delta=2a-q\). For \(\delta\ge0\),~\eqref{eq:fivebound} gives \(q\ge(5+23/8)\delta\), hence \(8q\ge63(2a-q)\), or \(71q\ge126a\). For \(\delta<0\) the last inequality is immediate. The augmentation cost \(\gamma_5\) disappears in the limit, proving the lower bound in Theorem~\ref{th:five}.

\subsection{Tetrahedra joined by triples}

For the upper bound we use blocks in which all rows have the same singleton peg \(i\). The pegs in \(S_i\) carry matchings and all other nonsingleton pegs carry triples. The cases \(|S_i|=2\) and \(3\) call for different blocks. With two matching labels an alternating path of four edges would repeat a label on the same sign. With three labels a simple path reading \(p,r,s,p,r,s\) can use each label once on each sign. Its end singletons complete the exchange. Thus large girth alone would allow such a collision in the three-matching case.

For three matchings we use disjoint tetrahedra and put the triples along affine lines. The aim is to ensure that any choice of one or two triples contributes odd parity in more tetrahedra than two singletons can correct.

Use nine tetrahedra indexed by the points of \(\F_3^2\). In each, peg \(i\) has four singleton colors and the three pegs of \(S_i\) are the three perfect matchings of \(K_4\). These colors belong to one tetrahedron only. Index the four row positions of each tetrahedron by the four directions of affine lines. For each line take the row at its own direction in each of its three tetrahedra. The twelve resulting triples partition the 36 rows on the remaining peg, since every point lies on exactly one line of each direction.

Sum a partial relation over each tetrahedron and reduce modulo two. Every matching contributes evenly. One selected triple has odd support in three tetrahedra. Two distinct selected triples have odd support in at least four, since two affine lines meet in at most one point. The singleton peg can supply at most two odd contributions, one per sign. Thus no triple participates. Restricting to the individual tetrahedra now gives exactly the transfers
\[
                  (\{i,p\},\{i,r\})\qquad (p,r\in S_i,\ p\ne r)
\]
by the tetrahedron computation in Lemma~\ref{lem:libraries}. Any such transfer occupies peg \(i\) on both signs, so only one tetrahedron can be active.

\subsection{Two matching labels and a finite cover}

With two matching pegs there are also two triple pegs. To control both at once, choose the incidence graph of the nonsingleton classes to have girth greater than 20. The support of a partial relation uses at most ten classes and must then be a forest.

Start with six rows. The two matchings are \(01|23|45\) and \(12|34|50\), and the triple partitions are \(024|135\) and \(012|345\). Join each row to the vertex for each class containing it. A finite cover of this bipartite graph preserves the two matchings and the two triple partitions. Give every lifted row a fresh singleton on peg \(i\). To obtain the required girth, properly color the base incidences greedily with seven labels, since each incidence meets at most six others. To label \(p\) assign the involution \(\sigma_p\) from the word construction in Section~\ref{sec:high}, with depth 20. An incidence \(uv\) lifts to \((u,g)(v,g\sigma_p)\) for every element \(g\) of the group these involutions generate. A nonbacktracking walk of length at most 20 reads a reduced word, which acts nontrivially by that construction. In the regular action the walk therefore cannot close.

Now select all incidences of every class in a reduced partial relation and attach the selected singletons as leaves. Every touched row has degree at least two, since its positive and negative totals agree. A cycle would use at most ten class vertices, contrary to the girth. Each component with an edge needs two leaves, and the only possible leaves are the at most two singletons on peg \(i\). The forest must be one path with a different singleton at each end, of opposite signs. All interior classes are doubletons. Their signs alternate and their number must be even. Their two matching labels also alternate. Four or more would reuse one label on the same sign, and zero would give identical end singletons. Exactly two edges remain. Conversely, any two intersecting edges of different matching labels give a transfer with their end singletons. These are precisely the signatures \((\{i,p\},\{i,r\})\) with \(p,r\in S_i\) and \(p\ne r\).

Table~\ref{tab:matrices} gives a smaller explicit cover. Orient every base incidence \(uv\) from row to class, label it by the indicated matrix \(M\in\mathrm{SL}_2(\F_{1009})\), and lift it to \((u,g)(v,gM)\), using \(M^{-1}\) in reverse. Starting at \((u,I)\) over each of the six base rows, the search in \file{five_factor_upper.py} gives 4,759 distinct endpoints of nonbacktracking walks of length at most ten, including the empty walk. Left multiplication carries the same test to every fiber. A cycle of length at most 20 would give two such walks from a row to the opposite vertex of the cycle. The matrix construction therefore has the required girth as well.

\begin{table}[htbp]\centering
\caption{The mixture for the five-factor diagonal. The number of rows of each type is proportional to \(h_i^*\). These multiplicities are independent of the lower-bound prices \(h_i\).}\label{tab:mix}
\smallskip
\begin{tabular}{c@{\qquad}ccccc}
\toprule
Type \(i\)&0&1&2&3&4\\
\midrule
Matching labels \(S_i\)&\(\{1,2,3\}\)&\(\{0,2,4\}\)&\(\{3,4\}\)&\(\{1,4\}\)&\(\{0,3\}\)\\
\(h_i^*\)&17&17&16&13&13\\
\bottomrule
\end{tabular}
\end{table}

All nine unordered transfer pairs in Table~\ref{tab:mix} are distinct across types. Each active block consumes two pegs on each sign, so at most two blocks could contribute to a balanced relation. One transfer cannot balance. Two must transfer the same pair in opposite directions and have different singleton pegs, which the table excludes. This proves repeatability with arbitrary multiplicities. The closure calculation gives 18 directed transfers and 29 states including zero.

It remains to choose multiplicities so that all five alphabets have the same size. Take \(h_i^*L\) rows of type \(i\), with \(L\) a common multiple of the two block sizes. Each such row contributes, on average, one color at its singleton peg, one half at a matching peg, and one third at a triple peg. Thus the number of colors on peg \(j\), multiplied by \(6/L\), is
\[
                  2\sum_i h_i^*+4h_j^*+\sum_{i:\,j\in S_i} h_i^* .
\]
The five orders agree when the last two terms have the same sum for every \(j\). The vector \((17,17,16,13,13)\) in Table~\ref{tab:mix} makes that sum 98. The common first term is 152, so the board has \(250L/6\) colors on each peg and \(76L\) rows. Copying and shrinking give \(c_5\le76\cdot6/250=228/125\), completing the proof of Theorem~\ref{th:five}. For comparison, five two-matching blocks with \(S_i=\{i+1,i+2\}\) modulo five and equal row counts give \(15/8\) by the same transfer argument.

\section{The saving below two}\label{sec:high}

Lemma~\ref{lem:limit} supplies the diagonal limit for each fixed \(d\). We now prove the two quantitative estimates for Theorem~\ref{th:gap}. The construction uses only doubletons before deleting rows. The converse starts from any resolving board, adds a bounded number of rows, and counts how often a singleton can be reached along different sequences of doubletons.

\subsection{Puncturing a graph of matchings}

For integers \(d\ge2\) and \(g\ge2\), take all words of length at most \(g\) on \(d\) letters with no two consecutive letters equal, including the empty word. On this finite set define a permutation \(\sigma_p\) for each letter \(p\). Delete a final \(p\) if present, append \(p\) if the last letter differs and space remains, and otherwise fix the word. The empty word acquires \(p\). Appending and deleting are inverse operations on their common pairs, so each \(\sigma_p\) is an involution. Reading any nonempty reduced word of length at most \(g\) from the empty word ends at that word, so the corresponding product of permutations is nonidentity.

Let \(\Gamma\) be the finite group these permutations generate and use its right Cayley graph with generators \(\sigma_p\). Each generator is a nonidentity involution and distinct generators have nonidentity product. The graph is therefore simple and \(d\)-regular with a perfect matching of each label. A nonbacktracking closed walk of length at most \(g\) would supply a nonempty reduced identity word, so the girth exceeds \(g\). The finite word action certifies nonidentity of the products. We take rows from the regular action on the group itself.

Take \(g=2d\). Write \(2a=|\Gamma|\) and use the edges of a matching as the \(a\) colors of its peg. Delete a set of rows, called holes, at mutual distances greater than \(2d\). Every color retains an endpoint. Any partial relation after cancellation selects at most \(2d\) distinct original edges. Their support is a forest by girth. At every retained row its signed degree must vanish, so all leaves of the forest would have to be holes. A component with an edge has two leaves at distance at most \(2d\), a contradiction. The reasoning applies unchanged to arbitrary disjoint copies.

A greedy choice deletes a row and removes its closed radius-\(2d\) ball from further consideration. Such a ball has size at most
\[
                        B_d=1+d\sum_{j=0}^{2d-1}(d-1)^j .
\]
At least \(\lceil2a/B_d\rceil\) rows are deleted. Thus \(2-c_d\ge2/B_d>0\). The construction is finite and fully explicit at each \(d\).

There is also a finite bound \(D_d(a,\ldots,a)\le2a-\lceil2a/B_d\rceil\) for every sufficiently large \(a\) at fixed \(d\). To see this directly, take two sides of size \(a\), with \(d\) disjoint perfect matchings (for example, cyclic shifts). Among such colored graphs minimize lexicographically the counts of cycles of lengths \(3,\ldots,2d\). If the shortest cycle has length \(\ell\le2d\), choose its edge \(xy\) and a same-label edge \(x'y'\) whose two ends are farther than \(2d\) from both \(x,y\), with \(x,x'\) on the same side. Such an edge exists once \(a>2B_d\), since each vertex in the two balls rules out only its incident edge of that label. Switch these edges to \(xy',x'y\). A short new cycle cannot use just one switched edge because the old endpoints are far apart. If it uses both, its two old segments must each join a pair of old partners, since any old segment between distant ends is too long. Each segment then has length at least \(\ell-1\) by old girth, and the new cycle has length at least \(2\ell\). The chosen \(\ell\)-cycle has disappeared and no shorter cycle has appeared, contradicting minimality. The resulting graph has the required girth and the same puncturing argument applies.

\begin{proposition}[Separation of holes]\label{pr:sharp}
For \(d\ge3\), mutual distance \(2d\) can fail to preserve resolution even if the original graph has girth greater than \(4d\). Thus the strict distance condition above is sharp as a guarantee depending only on the separation of holes.
\end{proposition}
\begin{proof}
Use the word construction with \(g=4d\). Take the length-\(2d\) walk whose consecutive pairs of labels, indexed by \(0\le j<d\), are
\[
                              j,\ (j+2)\bmod d .
\]
For \(d\ge3\) consecutive letters differ, both within a pair and between pairs. The walk is simple, since a repetition would give a short cycle. Its endpoints are at distance \(2d\), since a shorter path together with this one would contain a cycle of length less than \(4d\). The odd-position labels are a permutation of all pegs, as are the even-position labels. After deleting both endpoints, the odd edges and the even edges contribute one unit apiece at every interior vertex. Every peg compares different edges of the simple path. This is a genuine collision at the claimed separation.
\end{proof}

In dimension two the graph of matchings is a union of alternating even cycles. Distance greater than two between holes suffices, assuming girth greater than four. In a selected forest a path between consecutive holes along a component would need alternating signs through its interior. Three successive edges then use the same label on the same sign twice. A path of length at most two between holes is excluded by distance. For sharpness, number an alternating 12-cycle from zero and delete vertices \(0,2,6,8\). The path from \(0\) to \(2\) gives a transfer between the two labels. Reversing the signs on the path from \(6\) to \(8\) gives the opposite transfer. Together they balance. This explains the dimension restriction in Proposition~\ref{pr:sharp}.

\subsection{Counting trails with a prescribed endpoint}

Looking only at pairs of consecutive labels gives polynomial bounds (see Appendix~\ref{app:counts}). To obtain a factorial, one must count how many orders of distinct labels can take a singleton to one endpoint. The alternating sum along such a trail remembers the \emph{colors} on its positive and negative labels. Once their label sets are fixed, resolution forces any remaining ambiguity to be an Euler traversal of one fixed set of edges. Occasional repeated vertices cost far less than the factorial gain.

Work on a repeatable board on the diagonal, with \(q\le2a\), \(\delta=2a-q\), and \(V_*=\sum_i v_i=d\delta+E\). If \(V_*=0\) then \(\delta=0\). Assume \(V_*>0\). There are at most \(V_*+3E\le4V_*\) row positions whose classes are not doubletons. A fixed ordered sequence of matching steps acts as an injective partial map on rows, by reversibility.

Let \(d\ge64\), \(k=\lfloor d/32\rfloor\), \(R=\lfloor k/8\rfloor\). Choose a start uniformly among the \(V_*\) typed rows and independently choose \(k\) distinct labels uniformly in order. Let \(i\) be the type of the start. Call the resulting trail good when its word avoids \(i\), every requested matching step exists, and at most \(R\) steps arrive at a previously visited vertex.

\begin{lemma}\label{lem:good}
At least \(V_*(d)_k/2\) trails are good, where \((d)_k=d(d-1)\cdots(d-k+1)\).
\end{lemma}
\begin{proof}
The probability of using \(i\) is \(k/d\). Fix a prefix of \(j\) labels. The surviving starts have distinct endpoints, so at most \(4V_*\) choices of (original start, next unused label) fail at the next step. The denominator before discarding failed starts is \(V_*(d-j)\). Summing the first-failure probabilities costs at most \(4k/(d-k+1)\).

Stop counting revisits after the first missing step. Given any surviving history of \(j\) steps, at most \(j\) labels lead to an earlier vertex, by simplicity. The expected number \(r\) of revisits is at most \(k(k-1)/(2(d-k+1))\). Since \(r>R\) implies \(r>k/8\), Markov's inequality costs at most \(4(k-1)/(d-k+1)\). The three bounds sum to less than \(1/2\), using \(k\le d/32\), without conditioning the distribution of starts on survival.
\end{proof}

Write the vertices of a good trail as \(z_0,\ldots,z_k\) and its edges as \(e_1,\ldots,e_k\). Each edge has indicator \(\ind_{e_j}=\ind_{\{z_{j-1}\}}+\ind_{\{z_j\}}\). Iterating the one-step identity gives
\begin{equation}\label{eq:telescope}
 \ind_{\{z_k\}}=(-1)^k\ind_{\{z_0\}}+
                    \sum_{j=1}^{k}(-1)^{k-j}\ind_{e_j}.
\end{equation}
This is an equality of integer vectors at all rows, including any row visited more than once.

Fix the start type \(i\), the endpoint \(z_k\), and the two sets of labels on the positive and negative edge terms. If two good trails give these data, subtract~\eqref{eq:telescope}. On peg \(i\) the two start singletons now have opposite signs. Every edge label occurs once per trail and has the same prescribed sign in each expression. Moving terms across the equality and canceling identical classes thus gives a balanced relation unless the starting singleton colors and every edge color agree. Resolution excludes such a relation. Hence the data specify a start and a set of \(k\) distinct edges. Their order can still vary.

\begin{lemma}[Euler multiplicity]\label{lem:euler}
A good trail with \(r\) revisits has at most \(k^{2r+1}\) possible traversals for these data.
\end{lemma}
\begin{proof}
The fixed edge set is connected, has \(k+1-r\) vertices and has at most two degree-one vertices, because an Euler trail can meet a leaf only at an end. Summing \(\deg(v)-2\) gives \(2r-2\), so
\(\sum_v(\deg(v)-2)_+\le2r\). Traverse backwards from the fixed endpoint. A choice means a departure with at least two unused incident edges. At an ordinary vertex of degree \(h\) an arrival has consumed an edge before the first departure. The possible numbers of unused edges at departures with a choice are distinct integers in \([2,h-1]\). This gives at most \((h-2)_+\) choices there. At the initial vertex of the backwards traversal allow one extra choice for the first departure. Along every branch of the traversal tree, at most \(2r+1\) departures can branch, each in at most \(k\) ways. Suppressing forced moves gives the bound, including for a closed trail.
\end{proof}

To specify the data, choose \(i\), an endpoint, the \(k\) labels avoiding \(i\), and those on the negative edge terms of~\eqref{eq:telescope}. There are at most \(dq\binom{d-1}{k}\binom{k}{\lfloor k/2\rfloor}\) possibilities. Together with Lemmas~\ref{lem:good} and~\ref{lem:euler} this gives
\[
 \frac{V_*(d)_k}{2}\le
 dq\binom{d-1}{k}\binom{k}{\lfloor k/2\rfloor} k^{2R+1}.
\]
Now \(d\delta\le V_*\), \(q/a\le2\), and \(\binom{d-1}{k}\le(d)_k/k!\). Substitution yields the same bound for \(\delta/a\) as on the right below. If augmentation gave \(q>2a\), then \((2a-q)/a<0\) already. Augmentation changes this ratio by at most \(\gamma_d/a\). Letting \(a\to\infty\) at fixed \(d\) proves
\begin{equation}\label{eq:gap}
 2-c_d\le
 \frac{4 k^{2\lfloor k/8\rfloor+1}}
 {\lfloor k/2\rfloor!\,\lceil k/2\rceil!},\qquad k=\lfloor d/32\rfloor,\quad d\ge64 .
\end{equation}
Using \(\log n!=n\log n-O(n)\), which follows by bounding the sum of \(\log j\) by its integrals, the logarithm of this upper bound is at most \(-\tfrac34 k\log k+O(k)\). The puncturing estimate gives \(2-c_d\ge2/B_d\), with \(\log B_d=O(d\log d)\). Since \(k=\lfloor d/32\rfloor\), the two logarithmic estimates prove Theorem~\ref{th:gap}. At \(d=2048\),~\eqref{eq:gap} gives \(2-c_d<10^{-30}\).

\Needspace{12\baselineskip}
\section{Finite values}\label{sec:finite}

All eight exact values in Proposition~\ref{pr:finite} appear in Jung~\cite[Appendices~A and~C]{jungtable}. We give independent certificates by enumerating partitions of the landmark rows. The small values illustrate the failure of monotonicity and the two possibilities of equality and strict inequality in the projection bound. We also exhibit 17 landmarks for \(H(4,10)\).

\begin{proposition}\label{pr:finite}
Increasing one factor can decrease the metric dimension. In particular,
\[
 D_4(2,2,2,3)=3<4=D_4(2,2,2,2).
\]
The values on \((3,3,4,4),(3,3,4,5),(3,4,4,4),(3,4,4,5)\) are all six. Moreover
\[
 D_4(4,4,4,4)=7,\qquad D_4(5,5,5,5)=8,\qquad D_4(10,10,10,10)\le17.
\]
\end{proposition}

\begin{proof}
Table~\ref{tab:finite} gives the upper bounds. For each secret, encode its agreement vector by summing the four color-class indicators in base five. The board resolves if the number of distinct keys equals the product of the orders. For example, the three rows on \((2,2,2,3)\) give 24 distinct keys.

For the eight equalities it remains to exclude a board with one fewer row, since shorter boards could be extended to that size. On \(q\) labeled rows a peg of order \(a\) partitions the rows into \(a\) or \(a-1\) nonempty classes. Add one empty class in the latter case. Generate each partition once by assigning consecutive rows to an existing class or to a new final class. Keep one first peg of each block-size shape, since row permutations act transitively on that shape. Keep one second peg per orbit of the first peg's stabilizer. Equal-order pegs can be sorted by shape, and equal-order final pegs can be interchanged. Two identical final partitions of equal order at least two always permit a swap of distinct colors.

Encode a class by \(\sum_{j\in C}9^j\), and for distinct keys \(S\) put \(\Delta(S)=\{|x-y|:x,y\in S,\ x\ne y\}\). A column \(B\) extends an injective partial response list \(S\) precisely when \(\Delta(S)\cap\Delta(B)=\varnothing\). Indeed a common difference can be oppositely oriented to make an equal sum. A collision has this form because keys are distinct in each list. The base exceeds the maximum entry of any response, so equality as integers is exact. Prune after each peg and compare all remaining last pairs. Table~\ref{tab:exhaust} gives the full counts from \file{finite_cases.py}. Every final candidate fails the difference test.
\end{proof}

Bailey~\cite[Tables~1 and~11]{bailey} already lists \(\dim H(4,2)=4\) and \(\dim H(4,4)=7\). For \(H(4,5)\) and \(H(4,6)\), the variable-neighborhood search of Mladenovi\'c et al.~\cite{mkv} gave upper bounds of eight and ten, respectively. Jung supplies the matching lower bound for \(H(4,5)\).

For \(H(4,6)\), Abdollahi~\cite{mo} gave an explicit ten-landmark set. Projection to \(H(3,6)\) gives a lower bound of nine~\cite{jd}. An exhaustive nine-row search using row and column symmetries was documented by joce~\cite{joce}, and a subsequent proof submission reports the value ten~\cite{lts}. The certificate supplied here for this graph verifies the upper bound. For \(H(4,10)\) the same projection and the last board in Table~\ref{tab:finite} give \(15\le D_4(10,10,10,10)\le17\).

\begin{table}[H]\centering
\caption{Explicit resolving boards. A word gives four colors, one digit per peg. The six-color witness here and Abdollahi's previously published witness have both been checked directly.}\label{tab:finite}
\smallskip\small
\begin{tabular}{lrl}
\toprule
Orders & Rows & Queries\\
\midrule
\(2,2,2,2\)&4&\texttt{1000 0100 0010 0001}\\
\(2,2,2,3\)&3&\texttt{0110 1011 1102}\\
\(3,3,4,4\)&6&\texttt{2222 2003 1213 1113 1000 2132}\\
\(3,3,4,5\)&6&\texttt{2010 2112 2111 1213 2230 1224}\\
\(3,4,4,4\)&6&\texttt{1303 2022 2001 0133 0113 1020}\\
\(3,4,4,5\)&6&\texttt{2302 1100 0200 1310 2223 1324}\\
\(4,4,4,4\)&7&\texttt{0000 1111 2131 3213 3321 3332 3333}\\
\(5,5,5,5\)&8&\texttt{0200 4212 2314 0013 1212 0124 3021 2031}\\
\(6,6,6,6\)&10&\texttt{0501 0241 2223 5425 3005 3512 5333 1231 0310 3351}\\
\(10,10,10,10\)&17&\texttt{2468 0084 8001 7867 6850 1656 6459 8975 3497}\\
&&\texttt{4193 4752 8614 0841 5866 2635 2592 0273}\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]\centering
\caption{Partition exclusions. The columns count admissible first-two-peg orbit representatives, compatible third pegs over those representatives, and final tests after the last-peg interchange when available.}\label{tab:exhaust}
\smallskip\small
\begin{tabular}{lrrrr}
\toprule
Orders & Excluded \(q\)& Second representatives & Thirds & Final tests\\
\midrule
\(2,2,2,3\)&2&1&0&0\\
\(2,2,2,2\)&3&2&2&1\\
\(3,3,4,4\)&5&23&467&4,571\\
\(3,3,4,5\)&5&23&467&1,248\\
\(3,4,4,4\)&5&26&90&264\\
\(3,4,4,5\)&5&26&90&5\\
\(4,4,4,4\)&6&48&1,172&20,284\\
\(5,5,5,5\)&7&61&211&7,447\\
\bottomrule
\end{tabular}
\end{table}

By~\eqref{eq:properfinite}, the four examples of dimension six have respective proper-subproduct maxima \(5,5,6,6\). The finite diagonal witnesses illustrate a different obstruction. The five-color witness has a row singleton on two pegs, the six-color witness has two rows singleton on none, and every row of the ten-color witness is singleton on exactly one peg. Each of these witnesses misses a color on some peg, so two copies would miss two colors there.

\section{Further questions}

The uniform constants in~\eqref{eq:error} come from augmenting and rounding. Neither argument determines the additive correction even on the four-factor diagonal. A first finite question is whether the corrections on the 19 residue classes eventually stabilize. It would also be interesting to determine which center and singleton patterns can occupy a positive fraction of the rows when \(q/a\to32/19\).

The interval for \(c_5\) has width \(438/8875\). The five-factor lower bound fixes a global assignment of label pairs to owners and then charges noninternal positions one row at a time. In four factors a path through two linked centers imposes an additional constraint. Can a comparable exchange improve the five-factor bound? For large \(d\),~\eqref{eq:gap} determines the order of \(\log(1/(2-c_d))\). It remains open whether its ratio to \(d\log d\) has a limit and, if so, what the limit is.

\appendix
\section{Incidence counts before and after augmentation}\label{app:counts}

Here are elementary estimates that help locate where the sharper four-factor and high-dimensional obstructions enter. On any resolving board, let \(m_i\in\{0,1\}\) count the unused colors on peg \(i\), let \(x_i\) count its singletons, let \(n=\sum_i a_i\), and let \(t_r\) count rows singleton on exactly \(r\) pegs. Counting entries as in~\eqref{eq:count} gives
\[
 2a_i=q+2m_i+x_i-e_i,\quad
 (d+1)q=2n-2\sum_i m_i-\sum_{r\ge2}(r-1)t_r+E+t_0.
\]
Join each multiply-singleton row to its singleton pegs, and add one vertex adjacent to all pegs with a missing color. A simple cycle would let each peg choose its preceding and following objects as different classes on opposite signs, using the empty class for the extra vertex. The indicators would cancel, so the graph is a forest. Counting forest edges gives \(\sum_i m_i+\sum_{r\ge2}(r-1)t_r\le d\). With no missing colors the isolated extra vertex improves the bound to \(d-1\). In particular \((d+1)q\ge2n-2d+1\) for a nonempty board and \(d\ge3\). Equality at the weaker integer bound \(2n-2d\) would require every peg to miss a color, every row to have one singleton, and every other class to be a pair. In this case a disjoint-mask identity can be balanced with the empty colors on the missing sides. An edge between different types splits into singletons, so all pair partners have the same type. At any row take two nonsingleton labels. Equal partners give coincident classes. Distinct partners give a two-edge path whose edge difference equals a difference of singletons of the same type. Filling the missing sides on its two edge labels gives a collision in either case.

For example, a hypothetical resolving board on \(H(4,10)\) with 15 rows would have \(E+t_0\le\sum_i m_i-1\le3\). Indeed, the counting identity gives \(E+t_0=2\sum_i m_i+\sum_{r\ge2}(r-1)t_r-5\), and the forest bound controls the second sum. Thus only three units in total are available for excess class size and rows without a singleton.

On a repeatable diagonal board with \(\delta=2a-q\ge0\), put \(k_i=\max_z|N_i(z)|\). Lemma~\ref{lem:local} gives \(\sum_i\binom{k_i}{2}\le\binom d2\). For \(2\le K\le d-1\) at least \(J=\max(0,d-\lfloor\binom d2/\binom{K+1}2\rfloor)\) types have \(k_i\le K\). Each has at least \(\delta\) rows, each missing at least \(d-1-K\) internal labels. At a center a triangle of arrows supplies at most three positions. In a star at most \(K\) arrows enter a counted center type and at most one leaves the common index; if the common index is uncounted only its outgoing arrow contributes. Large classes account for at most \(3E\). Therefore
\[
 (d-1-K)J\delta\le(K+1)t+3E,\qquad
 q\ge\left(d+\frac{(d-1-K)J}{K+1}\right)\delta .
\]
For \(d\ge36\) take \(K=\lceil2\sqrt d\rceil\). The inequalities \(J\ge3d/4,\ d-1-K\ge d/2,\ K+1\le3\sqrt d\) give \(2-c_d\le16d^{-3/2}\). At \(d=5\), three edge-disjoint triangles in \(K_5\) would leave a single edge even though removing triangles preserves the parity of every degree. Thus at least three types have \(k_i\le2\). Using those three types gives \(q\ge7\delta\), or \(c_5\ge7/4\). Longer paths and nonuniform prices, respectively, sharpen these two bounds in Theorems~\ref{th:gap} and~\ref{th:five}.

\Needspace{6\baselineskip}
\subsection*{A direct count on the four-factor diagonal}

The coefficient \(32/19\) can also be recovered without the integer prices. For type \(i\), each loss in its tournament forbids the complementary pair of labels among its three nonsingleton pegs. Let \(\tau_i\) be the minimum number of labels meeting all these forbidden pairs. Zero, one, two or three losses give \(\tau_i=0,1,1,2\), respectively. Thus at least \(\tau_i\) positions on a type-\(i\) row are noninternal. Count only types with \(\tau_i>0\). At most three of their spokes meet any center, since four distinct tails would make a star whose common type owns three incoming labels and has \(\tau_i=0\). Therefore
\[
                  3(t+E)\ge\sum_i\tau_i v_i .
\]
In the transitive and both source-free tournaments, \(\sum_i\tau_i\ge4\), giving \(3(t+E)\ge4\delta\) on the diagonal whenever \(\delta=2a-q\ge0\).

For the remaining tournament write \(c_1=2,c_2=3,c_3=1\) and let \(b_i\) be the other peripheral index besides \(i,c_i\). With the cyclic owners in Section~\ref{sec:facets}, the forbidden pairs at peripheral type \(i\) are \(\{b_i,c_i\}\) and \(\{0,b_i\}\). Put \(H=v_1+v_2+v_3\). Among these rows let \(n_b\) count the internal \(b_i\)-positions, and \(h_c,h_0\) the noninternal \(c_i\)- and \(0\)-positions. Let \(R_b,R_c,R_0\) count the respective large-class incidences. Every internal \(b_i\)-position forces both other positions noninternal.

At \(z\in T\) let \(P_z,L_z\) count its spokes to peripheral type \(i\) with label \(b_i,c_i\), respectively, over the three \(i\). Among its \(P_z\) spokes let \(A_z\) be the set of types whose spoke has positive grade and \(B_z\subseteq A_z\) the types of grade two. Write \(P_*=\sum P_z,\ J_*=\sum(|A_z|+|B_z|)\). A spoke failing the first grade test uses a noninternal \(c_i\)-position outside the \(n_b\) rows. A spoke passing the first but failing the second uses a noninternal \(0\)-position on the \(c_i\)-partner, again outside those rows. Each partner map is injective on its type. Hence
\[
 \begin{split}
 H&= n_b+P_*+R_b,\qquad
 2P_*-J_*\le2(h_c-n_b)+(h_0-n_b),\\
 4H&\le 2P_*+J_*+2h_c+2h_0+4R_b .
 \end{split}
\]
To obtain the last line, substitute the bound on \(2P_*-J_*\) and use \(n_b\le h_0\).

If \(z,z'\) form a \(0\)-edge, \(i\in B_z\) precludes \(c_i\in A_{z'}\) by~\eqref{eq:cross}. Thus \(|B_z|+|A_{z'}|\le3\) in both directions. The spoke contribution of \(z\) to the last line is
\[
 W_z=2(P_z+L_z)+|A_z|+|B_z|
          +2\ind_{\{\text{\(0\)-partner of \(z\) is peripheral}\}} .
\]
Since \(P_z+L_z\le3\), paired centers contribute at most 18 together. If the \(0\)-partner has type \(i>0\), every counted arrow between peripheral pegs must meet \(i\). At most one enters \(i\), and it must have label \(c_i\) because the incoming \(0\) excludes \(b_i\). At most one has tail \(i\). Hence \(P_z+L_z\le2,\ P_z\le1\), giving \(W_z\le8\). A \(0\)-partner in \(V_0\) is impossible. If the \(0\)-class is large, distribute the bound \(W_z\le12\) as nine units at the row and three at its large-class incidence. All remaining large-class charges are \(4R_b+2R_c+2R_0\). Each peripheral large-class incidence costs at most four units and each source incidence at most three. With \(E'=e_1+e_2+e_3\) we get
\[
 4H\le9t+9e_0+12E',\qquad
             4(\delta_1+\delta_2+\delta_3)\le9(t+E)-E' .
\]
On the diagonal this again gives \(4\delta\le3(t+E)\). Since \(t+E=5q-8a\), we obtain \(19q\ge32a\) on the repeatable board. The six central rows of \(2U+V\) spend the three extra units on incidences of its two source triples. This accounts for the denominator in the diagonal construction.

\Needspace{12\baselineskip}
\section{Finite certificate data}\label{app:data}

\subsection{Four-factor block decompositions}\label{app:rays}

We give a direct construction on the cones in Section~\ref{sec:blocks}. In the ordered orthant with coordinates \((A,v,u,s)\), put \(x_1=A+u-3s\) and \(x_2=A+v-3u\). Use the transitive family on each of \(x_1\ge0\) and \(x_2\ge0\), and the cyclic family on each of \(0\ge x_1\ge x_2\) and \(0\ge x_2\ge x_1\). Intersect each region with the inequalities specifying which of the three forms in \(P\) and the active four-factor form is largest. The latter form is \(L,L,E_1,E_2\), respectively.

On \(A=1\) each resulting piece is a bounded polytope. Its vertices are precisely the feasible intersections of three independent face equations. The four regions give \(11,9,4,4\) distinct rays, respectively, and 14 in their union. Table~\ref{tab:rays} gives a block combination covering each ray at the claimed cost. A nonvertex lies on a segment whose ends belong to proper faces of its minimal face. Induction on the face dimension thus expresses every point as a convex combination of vertices. Interpolate the tabulated coefficients within a single piece, where both the family and the cost form are fixed, then rescale by \(A\). The origin has cost zero.

\begin{table}[H]\centering
\caption{Block coefficients on primitive rays, in the orders of Table~\ref{tab:blocks}. A blank means that the family is unused in the indicated subdivision. Multiplying a row by a common denominator gives literal blocks.}\label{tab:rays}
\smallskip\small
\begin{tabular}{ccc}
\toprule
\((A,v,u,s)\)&\((U,H_1,H_2,K)\)&\((U,V,C_1,C_2,C_3)\)\\
\midrule
\((1,0,0,0)\)&\((1/4,0,0,0)\)&\\
\((1,1,0,0)\)&\((1/6,1/9,0,0)\)&\\
\((1,1,1,0)\)&\((1/8,1/12,1/12,0)\)&\\
\((1,1,1,1)\)&&\((2/19,1/19,0,0,0)\)\\
\((2,1,0,0)\)&\((1/2,0,0,0)\)&\\
\((2,1,1,0)\)&\((1/2,0,0,0)\)&\\
\((2,1,1,1)\)&\((1/2,0,0,0)\)&\((1/2,0,0,0,0)\)\\
\((2,2,1,1)\)&\((1/3,2/9,0,0)\)&\\
\((3,3,2,0)\)&\((1/2,1/3,0,0)\)&\\
\((3,3,2,2)\)&\((6/13,0,1/13,4/13)\)&\((6/13,0,4/13,0,1/13)\)\\
\((3,3,3,2)\)&\((9/26,0,4/13,3/13)\)&\((9/26,0,4/13,3/13,0)\)\\
\((9,9,6,5)\)&\((3/2,1,0,0)\)&\((3/2,0,1,0,0)\)\\
\((12,12,12,7)\)&\((3/2,1,1,0)\)&\\
\((18,18,11,11)\)&\((3,1,0,1)\)&\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Five-factor certificates}

\begingroup
\setlength{\intextsep}{5pt}
\setlength{\abovecaptionskip}{4pt}

\begin{table}[H]\centering
\caption{Incidence voltages in \(\mathrm{SL}_2(\F_{1009})\), with matrix entries in row order. Each class word gives the row order for its two or three voltages.}\label{tab:matrices}
\smallskip\small
\begin{tabular}{ll@{\quad}lll}
\toprule
Partition & Class & First row & Second row & Third row\\
\midrule
Matching 1 & \texttt{01} & $(542,142,230,427)$ & $(931,545,440,483)$ & \\
 & \texttt{23} & $(815,271,845,796)$ & $(644,858,215,100)$ & \\
 & \texttt{45} & $(629,174,942,421)$ & $(572,505,710,805)$ & \\
\addlinespace[2pt]
Matching 2 & \texttt{12} & $(303,78,519,410)$ & $(9,822,769,166)$ & \\
 & \texttt{34} & $(919,848,179,522)$ & $(241,78,740,273)$ & \\
 & \texttt{50} & $(324,286,848,870)$ & $(57,976,933,876)$ & \\
\addlinespace[2pt]
Triples 1 & \texttt{024} & $(18,227,758,198)$ & $(438,790,750,65)$ & $(625,8,703,9)$\\
 & \texttt{135} & $(275,310,685,996)$ & $(883,827,232,231)$ & $(480,913,963,108)$\\
\addlinespace[2pt]
Triples 2 & \texttt{012} & $(384,662,725,748)$ & $(894,487,908,261)$ & $(575,76,602,971)$\\
 & \texttt{345} & $(575,454,306,110)$ & $(26,205,885,303)$ & $(904,526,697,996)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]\centering
\caption{The 31 exceptional price vectors, all with \(b=40\). The digits give the owners of the label pairs in lexicographic order. Columns list \((h_i)_{i=0}^4\) and the four \(w_{ip}\) for each \(i\), by increasing \(p\ne i\).}\label{tab:fiveprices}
\smallskip
\begingroup\footnotesize\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Owner & \(h\) & \(w_0\) & \(w_1\) & \(w_2\) & \(w_3\) & \(w_4\)\\
\midrule
2111000031 & 5,2,36,28,44 & 0,5,0,5 & 0,2,2,0 & 15,3,18,18 & 14,14,7,7 & 15,14,15,15\\
2111002031 & 5,5,30,30,45 & 0,5,0,5 & 0,5,0,5 & 15,0,15,15 & 15,15,5,10 & 15,15,15,15\\
2111003001 & 11,8,32,14,50 & 11,0,0,11 & 0,8,0,8 & 12,4,16,16 & 7,7,7,0 & 17,16,17,17\\
2111003010 & 11,8,34,12,50 & 11,0,0,11 & 0,0,8,8 & 12,5,17,17 & 6,6,6,0 & 17,16,17,17\\
2111003011 & 8,8,22,29,48 & 0,8,0,8 & 0,8,8,0 & 11,0,11,11 & 16,16,13,0 & 16,16,16,16\\
2111003012 & 8,8,17,34,48 & 0,7,1,8 & 0,8,8,0 & 3,14,17,0 & 16,15,18,3 & 16,16,16,16\\
\addlinespace[2pt]
2111003031 & 8,8,32,19,48 & 0,8,0,8 & 0,8,0,8 & 16,0,16,16 & 11,8,8,3 & 16,16,16,16\\
2111043111 & 44,0,11,32,28 & 6,16,22,22 & 0,0,0,0 & 1,5,5,6 & 16,13,16,3 & 14,13,14,1\\
2111300010 & 8,11,32,14,50 & 8,8,0,0 & 0,0,11,11 & 16,0,16,16 & 7,0,7,7 & 16,17,17,17\\
2111300100 & 8,8,29,22,48 & 0,8,8,0 & 0,8,0,8 & 16,0,13,16 & 11,3,8,11 & 16,16,16,16\\
2111300110 & 8,8,22,32,45 & 8,8,0,0 & 0,0,8,8 & 11,0,11,11 & 16,3,13,16 & 16,16,13,16\\
2111300130 & 8,9,20,30,48 & 0,8,0,8 & 0,0,9,9 & 0,10,10,10 & 16,15,1,14 & 16,16,16,16\\
\addlinespace[2pt]
2111300410 & 3,6,46,31,29 & 0,3,3,0 & 0,2,6,4 & 8,15,23,23 & 14,15,2,17 & 14,15,0,15\\
2111303031 & 22,8,29,8,48 & 11,11,0,11 & 0,8,0,8 & 0,16,16,13 & 8,8,0,0 & 16,16,16,16\\
2111303130 & 28,10,20,9,48 & 14,14,0,14 & 0,10,0,10 & 1,9,10,10 & 9,9,0,0 & 16,16,16,16\\
2111303132 & 38,8,17,5,47 & 16,19,3,19 & 0,8,0,8 & 1,16,15,2 & 5,5,0,0 & 16,16,16,15\\
2111303431 & 38,17,18,6,36 & 19,19,0,19 & 0,17,14,3 & 0,15,15,3 & 6,6,0,0 & 18,18,3,15\\
2111323031 & 32,8,19,8,48 & 16,13,3,16 & 0,8,8,0 & 8,0,11,11 & 8,0,8,0 & 16,16,16,16\\
\addlinespace[2pt]
2111323130 & 30,8,16,11,50 & 15,15,3,12 & 0,0,8,8 & 8,0,8,8 & 11,0,11,0 & 17,16,17,17\\
2111323431 & 50,8,22,11,24 & 16,17,17,17 & 0,8,0,8 & 11,0,11,11 & 11,0,11,0 & 12,12,0,12\\
2111340111 & 40,0,20,30,25 & 5,20,20,15 & 0,0,0,0 & 5,10,5,15 & 15,0,15,15 & 5,13,20,7\\
2111343031 & 29,5,30,5,46 & 15,0,15,14 & 0,5,3,2 & 0,15,15,15 & 5,5,0,0 & 23,15,23,8\\
2111343130 & 23,5,29,15,43 & 15,8,8,7 & 0,5,0,5 & 5,12,17,12 & 15,15,0,0 & 20,5,23,18\\
2111343132 & 45,5,20,5,40 & 15,15,15,15 & 0,0,5,5 & 5,15,15,5 & 5,0,5,0 & 20,15,20,5\\
\addlinespace[2pt]
2111343431 & 45,8,32,8,22 & 16,13,16,16 & 0,8,0,8 & 0,16,16,16 & 8,0,8,0 & 11,11,11,0\\
2112002031 & 6,14,14,30,51 & 6,0,0,6 & 7,7,7,7 & 0,14,14,0 & 15,15,15,0 & 15,18,18,18\\
2112042130 & 15,14,14,36,36 & 7,8,14,1 & 0,0,14,14 & 14,0,14,0 & 18,18,10,8 & 18,18,18,0\\
2112300130 & 8,8,32,19,48 & 8,8,0,0 & 0,0,8,8 & 0,16,16,16 & 11,8,3,8 & 16,16,16,16\\
2112302100 & 20,5,5,40,45 & 15,15,5,5 & 0,0,5,5 & 0,5,5,0 & 20,5,15,20 & 15,15,15,15\\
2112342000 & 5,40,20,20,30 & 5,0,0,5 & 0,20,20,20 & 10,5,20,5 & 15,0,15,5 & 15,15,15,0\\
2112342100 & 29,15,5,43,23 & 17,12,12,5 & 15,0,0,15 & 0,4,5,1 & 23,8,15,20 & 8,15,15,0\\
\bottomrule
\end{tabular}\endgroup
\end{table}

\endgroup
\Needspace{10\baselineskip}
\subsection*{Scope of the verification}

The \href{https://github.com/zxcipo753/metric-dimension-hamming-growing-alphabets}{project repository} contains the \href{https://github.com/zxcipo753/metric-dimension-hamming-growing-alphabets/tree/v1.1.0/verify}{verification programs and recorded results} for the discharging tables, block compatibility, cone intersections, finite exclusions and the matrix cover. In the \(38^4\)-secret diagonal check, the responses for each allocation of pegs to copies form a Cartesian product. Distinct allocations are separated on at least one copy. The high-dimensional program checks finite examples of the word construction, puncturing and trail counts. The trail bound, uniform error and sharp dominant-factor threshold have analytic proofs. The code also tests the \(2v\)-row construction on selected orders. Run \mbox{\texttt{python3 verify/verify\_all.py}} at the repository root to reproduce the finite checks.

\subsection*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, posed the problem, directed the proof strategy, and take responsibility for the content of the paper. AI assistants (Codex and Antigravity) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}